\documentclass[11pt,a4paper]{article}

\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage[scale=0.90]{tgheros}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,enumitem,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{navy}{HTML}{14334D}
\definecolor{accent}{HTML}{016661}
\definecolor{muted}{HTML}{435969}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=navy,
 pdfauthor={Joshua Andersson},
 pdftitle={Constructing permutations with prescribed differences in subquadratic time},
 pdfsubject={Combinatorial algorithms in finite abelian groups}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=1.65em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Zn}{\mathbb Z/n\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\len}{\ell}
\newcommand{\owner}{\mathsf{owner}}
\newcommand{\Insert}{\textnormal{\textsc{Insert}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareMathOperator{\supp}{supp}
\newcommand{\draftdate}{December 2026}
\newenvironment{procedure}[2]{%
  \begin{minipage}{\linewidth}\small\hrule\vspace{6pt}
  \noindent\textbf{#1}\quad #2\par\vspace{3pt}\hrule\vspace{3pt}
  \begin{enumerate}[label=\textcolor{muted}{\sffamily\arabic*},leftmargin=2em,itemsep=1pt]}%
  {\end{enumerate}\vspace{3pt}\hrule\end{minipage}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\sffamily\bfseries\color{navy}\fontsize{20}{24}\selectfont
  Constructing permutations with prescribed\\[3pt]
  differences in subquadratic time\par}
  \vspace{9pt}
  {\large Joshua Andersson\par}
  \vspace{3pt}
  {\small Master's student, Chalmers University of Technology, Gothenburg, Sweden\par}
  {\small \href{https://orcid.org/0009-0001-6927-7740}{ORCID 0009-0001-6927-7740}\enspace\textbar\enspace \draftdate\par}
\end{center}

\begin{abstract}
Let $G$ be a finite abelian group of order $n$. Hall proved that a list of $n$
elements of $G$ is the termwise difference of two permutations of $G$ exactly
when its sum is zero. The known general constructions we found
take quadratic time. We give a deterministic construction in
$\widetilde O(n^{4/3})$ time and a Las Vegas construction in expected
$\widetilde O(n^{6/5})$ time. Both use $\widetilde O(n)$ words of space
for an indexed group with constant-time addition and subtraction. If
one value occurs $\Omega(n)$ times, or if $\Omega(n)$ distinct
values occur, the expected time is nearly
linear. Our starting point is an insertion that reverses a path
in a graph defined by a reflection. Batching insertions with the
same reflection lets us charge for disjoint paths together.
The deterministic algorithm controls conflicts using two additive
energies. The randomised algorithm either reduces the counts of
overrepresented values along carefully chosen walks or uses two
reflections to insert several labels at once. Simpler algorithms
run in $O(n^{3/2})$ time and linear space. We also bound the number
of witnesses. For cyclic groups we determine, up to constants, the worst
cost of one insertion by the best reflection from a prescribed state,
including the insertion itself. The results and proofs were developed by AI
under the author's direction. Lean proofs give the witness bound and
verify the two main exponents and the input-dependent improvement
in explicit models of the work charged to a construction. Translating
these charges into time and space bounds uses the implementation
arguments in the paper.
\end{abstract}

\section{Introduction}

Suppose that $n$ objects occupy $n$ positions on a circle. Each object has a
prescribed clockwise displacement, and we may choose their starting positions.
Can we place the objects so that after one simultaneous move there is again
exactly one object at each position? This is the \emph{Chair Game}
of the 2024 Nordic Olympiad in Informatics~\cite{ChairGame2024}.

Writing the positions as $\Zn$, let $x_i$ denote the displacement of object $i$.
We need two permutations $p,q$ of the residues such that
\begin{equation}\label{eq:problem}
                  q_i-p_i=x_i \qquad (1\le i\le n).
\end{equation}
This formulation includes repeated displacements. Each occurrence keeps its
own index. Negating the starting positions gives the equivalent problem of
writing a prescribed list as a termwise sum of two permutations.
The latter is problem C7 of the 2005 International Mathematical
Olympiad shortlist~\cite[pp.~22--23]{IMO2005}, credited to Ricky Liu
and Zuming Feng in the AoPS collection~\cite[p.~3]{AoPS2005}.

The same question makes sense in any finite abelian group $G$ of order $n$.
Summing \eqref{eq:problem} gives the necessary condition $\sum_i x_i=0$.
In 1952, Marshall Hall Jr.~\cite[\S2, pp.~584--587]{Hall1952} proved that this condition suffices.
His constructive proof starts with the identity permutation and repeatedly
changes two displacements of fixed total. Hall bounds each change by $n-2$
elementary steps for $n\ge2$. Del Lungo, Marini and Mori
\cite[after Theorem~3.1, pp.~2659--2660]{DelLungoEtAl2009} explicitly
record linear time for testing feasibility and quadratic time for the
constructions arising from Hall's proof and that of Salzborn and Szekeres.
We have not found a published subquadratic bound for unrestricted lists.
This paper gives the following bounds.

\begin{theorem}\label{thm:main}
Given a zero-sum list of $n$ elements of a finite abelian group $G$ of order $n$,
one can construct two permutations satisfying \eqref{eq:problem} in deterministic
$\widetilde O(n^{4/3})$ time and $\widetilde O(n)$ words of space.
Here $\widetilde O$ suppresses powers of $\log(2n)$.
\end{theorem}

For a bound sensitive to the multiplicities, write
$f_1\ge f_2\ge\cdots\ge f_S>0$ for the counts of the $S$
distinct displacement values, in decreasing order. Define
\[
           J=\min\{1\le j\le S:j(f_1+\cdots+f_j)\ge n\}.
\]

\begin{theorem}\label{thm:sharper}
Under the same assumptions, a Las Vegas construction takes expected
\[
       \widetilde O\big(n\min\{n^{1/5},J,n/S\}\big)
\]
time and $\widetilde O(n)$ words of space. The expectation is over
the internal choices, for each fixed input.
\end{theorem}

For example, $J\le\lceil\sqrt S\rceil$ by averaging. Also
$J\le j=\lceil n/f_1\rceil$ since $j\le S$ and $jf_1\ge n$.
For lists with a bounded
number of distinct labels, or even a single value of multiplicity
$\Omega(n)$, this gives a nearly linear expected time bound.
The same is true with $\Omega(n)$ distinct labels.

For $G=\Zn$, take $a_i=q_i$ and $b_i=-p_i$ to obtain $a_i+b_i=x_i$.
Alternatively, put displacement $x_i$ at chair $p_i$ to obtain the
circular arrangement in the opening question.

\paragraph{Model.}
We work on a word RAM with $\Theta(\log(n+2))$-bit words, with a large enough
constant for arithmetic on the polynomially bounded counters below.
For larger integers we charge for all words and for the arithmetic
on them, as detailed in Section~\ref{sec:blend} and
Appendix~\ref{sec:convolution}.
Elements of $G$ have distinct indices $0,\ldots,n-1$. Given indices, we can
compute the index of a sum or difference in constant time. In the cyclic case
these are ordinary modular operations. We account for all auxiliary storage
and preprocessing. The algorithm needs no supplied decomposition of $G$.
The randomised algorithms use independent random words. Uniform choices
from an indexed set of polynomial size take constant expected time by
rejection sampling. The space bounds hold for every run.

\paragraph{Decision and construction.}
The decision problem takes $\Theta(n)$ time for an explicit list.
On the all-zero input, changing one uninspected entry to any nonzero value
changes the answer when $n>1$. Even a randomised algorithm with error at most
$1/3$ must inspect each position with probability at least $1/3$ on that input,
by coupling its random choices before and after the change. Explicitly
writing a witness takes $\Omega(n)$ time. The optimal complexity of construction remains unclear.

We also study two more specific questions. How much work can one
step of a reflection algorithm require, even with full knowledge of
the remaining list? In Appendix~\ref{sec:shortest-path} we show that
from a prescribed state with $m$ holes and $d$ distinct available
values the sharp worst-case scale for the cost including the insertion
itself is
\[
  \min\{n,\,n^2/m^2,\,n^{3/2}/(m\sqrt d)\}.
\]
For every $2\le m<n$ and $1\le d\le m$ we exhibit a cyclic state
of order $n$ in which every choice of the next value and ordered
hole pair costs at least a constant times this quantity.
For instance, even at prime orders with
$m=d=\Theta(n^{1/3})$ every path can have linear length. The
constant guaranteed for a prescribed order is small. If the order can
vary by a constant factor, we can force lengths at least $n/2-o(n)$.

How many solutions
does a feasible instance have? By running insertions backwards we
obtain a lower bound within a factor $n$ of the mean number of
witnesses (Section~\ref{sec:limitations}).

\subsection{How the speedup works}

During the construction, we maintain a partial assignment with distinct
sources and distinct destinations. To insert a new displacement $x$, take
two free sources $s,t$ and set $h=x+s+t$. Associate to each old pair $(p_i,q_i)$
the arc $p_i\to h-q_i$. Reversing the path ending at $s$ frees the destination
$t+x$. This operation, in the form used by Di and Peng~\cite[Lemmas~1 and~2]{DiPeng2026},
can take linear time. To limit the total cost we exploit the
fact that for a fixed $h$ the paths ending at different free sources
are disjoint.

The simplest application is probabilistic. With $m$ free sources,
there are $m(m-1)$ ordered choices of $(s,t)$. For any fixed $h$,
each $s$ determines at most one $t$. The sum of the lengths of the
corresponding paths is at most $n$. Summing over the $n$ choices of
$h$ gives an average of $O(n^2/m^2)$, which first reaches the trivial
bound $n$ around $m=\sqrt n$. This yields Theorem~\ref{thm:random}.
A deterministic variant searches for triples $(i,s,t)$ with a common
sum $x_i+s+t$ and distinct indices and holes. Appendix~\ref{sec:elementary}
uses only a pair-count table to obtain the same $O(n^{3/2})$ time bound.

\paragraph{The deterministic algorithm.}
We prepare the final part of the list in advance.
Let $L=\lfloor n^{1/3}\rfloor$. Order the input by placing the first
copy of each value before all second copies, then the third copies,
and so on. Reserve a prefix of at most $L^2$ indices. Section~\ref{sec:assemble}
chooses its length so that the following two tasks fit together.
\begin{itemize}
\item To realise the reserved prefix last, we need a bound of
$\lceil m/L\rceil$ on the multiplicity in every shorter prefix of length
$m$. Section~\ref{sec:sparse} uses this bound and additional path reversals
to spread out free positions. Two sums of squares control conflicts
between candidate triples, yielding enough disjoint insertions for
$\widetilde O(nL)$ total time.
\item To realise the complement first, we exploit a dichotomy.
If $L^2$ positions are reserved, the abundance of free positions makes
it possible to find large batches directly by convolution
(Section~\ref{sec:dense}). Otherwise the complement has fewer than $L$
distinct values. We combine monochromatic permutations and round the
counts, leaving only $O(L\log(2n))$ insertions to handle individually
(Section~\ref{sec:blend}).
\end{itemize}

\paragraph{The randomised algorithm.}
We use two quite different constructions depending on the input.
If the most frequent $L$ values have total multiplicity at least
$n/L$, we start with a single displacement at every position.
We decrease the excess counts gradually. We sample a visit to a
value in excess along a walk of proposed replacements. Short closed
segments can be used immediately. When this fails, we find a longer
segment that removes many excess copies at the price of leaving one
more position free. Section~\ref{sec:cut-correction} bounds the
search cost over all segment lengths. This gives the term $nJ$.

For the other inputs, we extend a partial assignment by sequences
of exchanges. In an exchange we take the destination of an assigned
label, freeing its source for the next step. A walk can even begin
at an occupied position. One reflection frees its start and a second
completes the insertion. We choose the first reflection after fixing
the transition rule. This lets us estimate collisions by averaging
over translates of the unused destinations (Section~\ref{sec:virtual}).
Sampling logarithmically many steps suffices when enough distinct
labels are available, giving the term $n^2/S$.

For the uniform bound take $L$ of order $n^{1/5}$ up to logarithmic
factors. With $m$ free positions, we aim to fill about $m/L$ more
per linear-time scan. This calls for $n/(mL)$ distinct endpoints
per starting position, or about $n/L^2$ near the end. When short
walks give too few endpoints, we reserve repeated labels for longer
walks and limit the number of times different walks can visit the
same position. Section~\ref{sec:extension} explains the two ways of
doing this and how to restore the multiplicities after using the
reserve.

The fastest uniform bound is asymptotic. The estimates use large
powers of $\log(2n)$, so they can require very large $n$ before
they improve on the simpler algorithms.

\subsection{Related formulations}

The version with $n-1$ differences is attributed to Salzborn
and Szekeres~\cite{SalzbornSzekeres1979} by Del Lungo, Marini and
Mori~\cite[p.~2659]{DelLungoEtAl2009}. Ullman and Velleman
\cite[Theorems~1--2, pp.~201--203]{UllmanVelleman2019} explain the
equivalence with Hall's theorem. Every list of length less than $n$ is
the difference of two injections. Conversely, after realising $n-1$
differences, the unique remaining source and destination give the last
prescribed difference if the sum condition holds.

The freedom to choose two unused sources in an insertion already appears
in Ullman and Velleman's proof of Theorem~1. A solution to \emph{Chair Game}
by 251Sec~\cite{Luogu2025}, crediting an earlier AoPS discussion, describes
a sequence of repairs by a common geometric reflection and notes that
quadratic time is possible. Hollmann, Khathuria, Riet and Skachek
\cite[preprint, Theorem~4.2, equations~(1)--(2)]{HollmannEtAl2023}
start from two arbitrary unused destinations $u,v$ in a finite
abelian group. To insert $x$ they preserve the parameter $u+v-x$,
which gives the same reflection after interchanging sources and
destinations. See also their Theorem~4.4 for Hall's theorem and
Liu~\cite[Lemma~15.1, pp.~49--50]{BowenLiu2026} for a recursive version. We follow the explicit digraph formulation
of Di and Peng~\cite[\S2, pp.~3--4]{DiPeng2026}. A single path reversal
to change a free source and a free destination also appears, in recurrence
form, in Hou, Hu and Wang~\cite[Lemma~3.1]{HouHuWang2026}.
Our contributions here are scheduling many insertions under one
reflection, controlling their conflicts by two energies, and obtaining
exchange walks by combining random sampling, flows and a reserve
of repeated values.

In discrete tomography the cyclic problem asks for a permutation matrix
with specified counts on its wrapped diagonals. Del Lungo~\cite{DelLungo2002}
gives an $O(kn^2)$ algorithm for a sum of $k$ such matrices on a cylinder.
Here $k=1$ suffices. Frosini, Battaglino, Rinaldi and Socci
\cite[Proposition~2 and Theorem~11]{FrosiniEtAl2015} give the sum
formulation and a quadratic analysis. The two reductions take linear time when a permutation
matrix is represented by its nonzero positions. The same condition
characterises which multisets can be permuted into juggling sequences
\cite[Theorem~2.1]{BrualdiSchroeder2018}.

Another formulation uses edge colouring with delays. Take
$n-1$ parallel edges between a transmitter and a receiver,
and $n$ time slots modulo $n$. An edge sent at time $p_i$ with
delay $x_i$ arrives at $p_i+x_i$. Requiring distinct times
at each end gives exactly the problem with one spare slot.
Alon and Asodi~\cite[start of \S3 of the preprint]{AlonAsodi2007}
credit Haxell, Wilfong and Winkler with applying Hall's theorem
to this case.

A related problem fixes a set $B$ of $r$ sources in advance and asks for an
assignment of $r$ displacements to them with distinct destinations. Deza,
Gerard, Ma and Pokutta~\cite[Theorem~3.2]{DezaEtAl2026} study the case of bounded support.
Hou, Hu and Wang~\cite[Theorem~1.1]{HouHuWang2026} and
Di and Peng~\cite[Theorem~1]{DiPeng2026}
treat consecutive sources in $\Zn$ for $r<n$.
Di and Peng's Lemma~2 allows an arbitrary set of at least $r+1$
eligible sources. We use the same insertion with one spare source.

For binary vector spaces, Yohananov and Yaakobi
\cite[Algorithm~7 and Theorem~41]{YohananovYaakobi2022} use alternating
cycles with a common translation in a construction for functional batch
codes. Zabokritskiy~\cite[\S5.1, Lemma~24]{Zabokritskiy2026}
explains its relation to Hall's problem in the case of two cosets
of a hyperplane.

\paragraph{How this paper was made.}
The author posed the problem and directed the investigation. OpenAI
Codex agents developed the algorithms, proofs and lower bounds,
searched for prior work, wrote the manuscript, implemented several
of the algorithms and prepared the Lean proofs. Google
Gemini Neon and Anthropic Claude Opus independently reviewed earlier
drafts. Section~\ref{sec:lean}
specifies which statements have been checked in Lean.

\section{Reflections and insertions}\label{sec:insert}

A \emph{partial realisation} on a set $J$ of input indices consists of
pairs $(p_i,q_i)_{i\in J}$ satisfying \eqref{eq:problem}, with all $p_i$
distinct and all $q_i$ distinct. A \emph{hole} is an unused source. For each
$h\in G$, let $D_h$ be the directed graph on $G$ with one labelled arc
\begin{equation}\label{eq:graph}
                 p_i \longrightarrow h-q_i \quad\text{for each }i\in J.
\end{equation}
Both indegrees and outdegrees are at most one. Every component is a directed
path, an isolated vertex, or a cycle. Every hole $s$ ends a unique path
$P_h(s)$, allowing paths of length zero. Write $\len_h(s)$ for its number of arcs.

\begin{lemma}[Reflection insertion {\cite[Lemmas~1--2]{DiPeng2026}}]\label{lem:insertion}
Let $s,t$ be distinct holes, let $i\notin J$, and put $h=x_i+s+t$.
If $P_h(s)$ starts at $u$, reverse that path and insert the arc $t\to s$
with label $i$. The resulting graph represents a partial realisation on
$J\cup\{i\}$. Its set of holes is
\[
                 (H\setminus\{s,t\})\cup\{u\},
\]
where $H$ was the old set of holes. The operation takes $O(1+\len_h(s))$ time.
\end{lemma}

\begin{proof}
An arc $v\to w$ in $D_h$ represents the pair $(v,h-w)$, of difference
$h-v-w$. Hence reversal preserves its difference. The path ending at $t$
is a different component from the path ending at $s$. After reversal, $s$
has no incoming arc and $t$ still has no outgoing arc. Adding $t\to s$
therefore respects the degree constraints and realises $h-t-s=x_i$.
The two paths have become one path ending at $u$, including when $u=s$.

Store the index occupying destination $q$ in $\owner[q]$, using $\bot$ for
an empty slot. To walk backwards from a vertex $v$, inspect $\owner[h-v]$.
If it contains $j$, the predecessor is $h-v-x_j$. The following loop
writes the incoming label into each visited slot and carries the old label
to the next slot. This performs the reversal in place.

\begin{center}
\begin{procedure}{\Insert$(i,s,t)$}{Return the new hole and update $\owner$.}
\item Set $h\gets x_i+s+t$ and $v\gets s$.
\item Repeat the following steps.
\begin{enumerate}[label=\alph*.,leftmargin=1.8em,topsep=1pt]
\item Set $q\gets h-v$ and $j\gets\owner[q]$.
\item Set $\owner[q]\gets i$. If $j=\bot$, return $v$.
\item Set $v\gets q-x_j$ and $i\gets j$.
\end{enumerate}
\end{procedure}
\end{center}
The visited vertices, and thus the slots $h-v$, are distinct. Each iteration
uses constant time, and the final one encounters an empty slot.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.64cm,y=1cm,
  vertex/.style={circle,draw=navy,fill=white,minimum size=7.6mm,inner sep=0pt,text=navy},
  hole/.style={vertex,draw=accent,fill=accent!9,line width=0.9pt},
  edge/.style={-{Stealth[length=2mm]},draw=navy,semithick},
  newarc/.style={edge,draw=accent,line width=1.1pt},
  lab/.style={above=1pt,inner sep=2pt,font=\small}]
\node[anchor=east,font=\sffamily\small] at (-.5,0) {Before};
\node[anchor=east,font=\sffamily\small] at (-.5,-1.35) {After};
\foreach \x/\v in {0/1,2/2,3/5}
  \node[vertex] (a\v) at (\x,0) {$\v$};
\node[hole] (a4) at (1,0) {$4$};
\node[hole] (a9) at (4,0) {$9$};
\draw[edge] (a1)--node[lab] {$2$} (a4);
\draw[edge] (a2)--node[lab] {$0$} (a5);
\draw[edge] (a5)--node[lab] {$4$} (a9);
\foreach \x/\v in {0/1,1/4,2/9,3/5}
  \node[vertex] (b\v) at (\x,-1.35) {$\v$};
\node[hole] (b2) at (4,-1.35) {$2$};
\draw[edge] (b1)--node[lab] {$2$} (b4);
\draw[newarc] (b4)--node[lab] {$5$} (b9);
\draw[edge] (b9)--node[lab] {$4$} (b5);
\draw[edge] (b5)--node[lab] {$0$} (b2);
\node[anchor=west,font=\small] at (4.65,0) {$t=4,\ s=9$};
\node[anchor=west,font=\small] at (4.65,-1.35) {$u=2$};
\end{tikzpicture}
\caption{An insertion in $\mathbb Z/11\mathbb Z$. The two affected components
of $D_7$ are shown. Numbers on arcs are prescribed differences.
Inserting $5$ with holes $4,9$ uses $h=5+4+9\equiv 7\pmod{11}$.
The path ending at $9$ reverses and the new arc connects the two paths.}
\label{fig:insert}
\end{figure}

If the allowed sources form a subset $I\subseteq G$, take $s,t\in I$.
Every vertex of $P_h(s)$ except $s$ is already a used source, so no
assignment leaves $I$. Thus any list of $r<|I|$ labels can be inserted.
For the full problem, take $I=G$ and insert $n-1$ labels. The last label is
forced by the zero-sum condition. The output pairs are recovered in one
scan by setting $q_i=q$ and $p_i=q-x_i$ whenever $\owner[q]=i$.

\begin{lemma}[Disjoint paths]\label{lem:disjoint}
For each fixed $h$ and each set of holes $H_0$,
\begin{equation}\label{eq:budget}
                  \sum_{s\in H_0}\len_h(s)\le |J|.
\end{equation}
Moreover, suppose a family of triples $(i,\{s,t\})$ uses distinct new indices,
pairwise disjoint pairs of holes and one common value $h=x_i+s+t$.
All the insertions can be performed in any order, with either orientation
of each pair. A family of size $b$ costs $O(|J|+b)$ time.
\end{lemma}

\begin{proof}
Distinct terminal vertices belong to different path components, which proves
\eqref{eq:budget}. Each insertion changes only the two components ending
at its selected holes in the same graph $D_h$. The remaining selected
components therefore stay unchanged. Summing the cost in
Lemma~\ref{lem:insertion} proves the assertion.
\end{proof}

\begin{lemma}[Changing holes, cf.\ {\cite[Lemma~3.1]{HouHuWang2026}} and
{\cite[Lemma~1]{DiPeng2026}}]\label{lem:flip}
Let $R$ be the set of unused destinations, and $H$ the set of holes.
The path starts in $D_h$ are precisely $h-R$. Pairing each start with
the end of its path gives a bijection from $h-R$ to $H$. One can
replace any subset of the ends by their paired starts, without changing
the realised indices, in $O(n)$ time.
\end{lemma}

\begin{proof}
A vertex $u$ has indegree zero exactly when $h-u\in R$. Each path,
including an isolated vertex, has one start and one end. Reverse the
selected paths as in Lemma~\ref{lem:insertion}, omitting the new arc.
This amounts to starting the loop with the empty label $\bot$ and
with $h$ already fixed. A reversal replaces its end by its start among
the holes. All other paths of $D_h$ are unaffected, and
\eqref{eq:budget} bounds the total work.
\end{proof}

\section{A randomised algorithm in input order}\label{sec:random}

\begin{theorem}\label{thm:random}
Choose a uniform ordered pair of distinct holes at each insertion, taking
the first $n-1$ labels in input order. Complete the last slot as above.
The algorithm always succeeds on zero-sum inputs, uses $O(n)$ words and
takes $O(n^{3/2})$ time both in expectation and with probability
$1-\exp(-\Omega(\sqrt n))$.
\end{theorem}

\begin{proof}
Condition on the entire history just before processing the next value $x$,
when $m\ge2$ holes remain. Let $T_m$ be the length of the path reversed
at this step. For each fixed $h$ and $s$ at most one $t$ gives $h=x+s+t$.
By \eqref{eq:budget},
\[
  \sum_{\substack{s,t\in H\\s\ne t}}\len_{x+s+t}(s)
     \le \sum_{h\in G}\sum_{s\in H}\len_h(s) \le n(n-m).
\]
Consequently the conditional expectation of $Y_m=T_m/n$ is at most
$a_m=\min\{1,n/(m(m-1))\}$. With $k=\lceil\sqrt n\rceil$, telescoping gives
\[
             \sum_{m=2}^n a_m\le k-1+n/k \le 2\sqrt n.
\]
This proves the expectation bound on path traversals. Since $0\le Y_m\le1$,
convexity gives $\E[e^{Y_m}\mid\text{history}]\le 1+(e-1)a_m$.
Taking successive conditional expectations bounds
$\E\exp(\sum_m Y_m)$ by $\exp(2(e-1)\sqrt n)$. The probability that
$\sum_m Y_m>5\sqrt n$ is therefore exponentially small in $\sqrt n$.

Keep the holes in an array. Swap the chosen $t$ with the last entry,
pop it, sample $s$ from the remaining entries and overwrite it with the
returned hole. Each sample can use rejection from a power-of-two range
with acceptance probability at least $1/2$. The total number of trials
exceeds $8n$ with probability $\exp(-\Omega(n))$, by the binomial tail
bound. This accounts for the remaining work.
\end{proof}

The choice of holes matters. In $\Zn$ one can keep a distinguished hole $s$,
initially $0$, choose $t=1,2,\ldots,n-1$ in turn and let the returned hole
become the new $s$. Prescribe $x=-s-t$ at each step, and balance the total
with the final label. This specifies a fixed input recursively for that rule.
The graph $D_0$ consists of one growing path ending at $s$ and isolated
vertices. Each insertion reverses the whole path and extends it by one arc.
The rule traverses $(n-1)(n-2)/2$ arcs. This lower bound concerns a
particular implementation of insertion.

\section{Finishing a list with bounded multiplicities}\label{sec:sparse}

Fix $L=\lfloor n^{1/3}\rfloor$ and $p=L^2$. We use $\widetilde O$ to
suppress powers of $\log(2n)$. For functions on $G$, write
\[
  (f*g)(w)=\sum_{v\in G} f(v)g(w-v),\qquad \check f(v)=f(-v).
\]
We use exact integer convolutions of polynomially bounded coefficients
in $\widetilde O(n)$ time and space. Appendix~\ref{sec:groups} justifies
this primitive for our group model. The indicator of $S$ is denoted by
$\mathbf 1_S$. For a set $X$ of input indices let $f_X(v)$ count the
occurrences of $v$ among $(x_i)_{i\in X}$.

\begin{lemma}[Completion]\label{lem:sparse}
Suppose at most $p$ indices remain unrealised, in a specified order.
Suppose also that in every prefix of length $m\ge1$ of this order, each
value occurs at most $\lceil m/L\rceil$ times. We can complete the
realisation of a zero-sum instance deterministically in $\widetilde O(nL)$
time and $\widetilde O(n)$ space.
\end{lemma}

We first describe the difficulty. To use Lemma~\ref{lem:disjoint} we
seek many triples $(i,s,t)$ with a common sum $x_i+s+t$. We must avoid
using the same index or hole twice. A sum may be popular simply because
one index, or one hole, belongs to many of its triples. We will move
the holes to control these two types of concentration simultaneously.

At the start of a stage, $m$ unrealised indices form a prefix. If
$m<\max\{32,L\}$, finish with single insertions and the forced last
slot, at cost $O(nL)$. Otherwise set
\[
      b=\lceil m/L\rceil,\qquad r=\lfloor m/16\rfloor.
\]
We realise the last $r$ indices of the prefix in any order, restoring the
prefix condition for the next stage. Divide a stage into rounds. At the
start of a round let $X$ consist of the remaining indices among those $r$,
and put $\ell=|X|>0$. The round ends as soon as at most $\ell/2$ of
them remain. Throughout a round there are at least $15m/16$ holes.
We will use
\begin{equation}\label{eq:scales}
    L\le m\le L^2,\qquad m^2/n\le b\le 2m/L,\qquad
    \sum_v f_X(v)^2\le b\ell .
\end{equation}

\subsection{Choosing the holes}

Write $f=f_X$. For a set $P$ of holes, put
\[
 Q=\mathbf 1_P*\mathbf 1_P,\quad D=\mathbf 1_P*f,\qquad
 E(P)=\sum_w Q(w)^2,\quad E(P,X)=\sum_w D(w)^2.
\]
Here $Q$ counts ordered pairs, including the diagonal. The two sums of
squares are the additive energy of $P$ and its mixed energy with the
multiset of labels in $X$.

\begin{lemma}[Reversing paths to control both energies]\label{lem:energy}
At the start of a round, we can change the partial realisation on its
current indices and obtain a subset $P$ of $\lfloor m/2\rfloor$ holes
satisfying
\begin{equation}\label{eq:energies}
              E(P)=O(bm^2),\qquad E(P,X)=O(bm\ell).
\end{equation}
This takes deterministic $\widetilde O(nL)$ time and $\widetilde O(n)$ space.
\end{lemma}

\begin{proof}
Start with $P=\varnothing$. Keep its members free as it grows. For a
candidate $v$ define
\[
 U(v)=\sum_{a\in P}Q(v+a),\qquad
 V(v)=\sum_x f(x)D(v+x),\qquad
 \Phi(v)=\ell U(v)+m V(v).
\]
The two terms measure the increase in the energies. If $v\notin P$,
expanding the squares gives
\begin{align}
 E(P\cup\{v\})-E(P)
     &=4U(v)+2Q(2v)+4|P|+1, \label{eq:incr1}\\
 E(P\cup\{v\},X)-E(P,X)
     &=2V(v)+\sum_x f(x)^2. \label{eq:incr2}
\end{align}
Indeed, adding $v$ increases $Q$ by twice the indicator of $v+P$
and by one at $2v$, which lies outside $v+P$. The increase in $D$
is the translate $f(\,\cdot-v)$.

We add up to $b$ holes at a time using a common reflection $h$. At the
start of each such group of additions, let $H,R$ be the current sets of
holes and unused destinations, and let $M=|H|=|R|\le m$. The total
potential is
\begin{equation}\label{eq:mass}
   \sum_{v\in G}\Phi(v)=\ell |P|^3+m|P|\ell^2\le 2\ell m^3.
\end{equation}
Choose $h$ minimising $(\mathbf 1_R*\Phi)(h)$. By averaging,
\begin{equation}\label{eq:massstart}
  \sum_{v\in h-R}\Phi(v)\le 2M\ell m^3/n\le 2b\ell m^2.
\end{equation}
The candidates are the starts of the paths ending in $H\setminus P$ in
$D_h$. They are distinct members of $h-R$ by Lemma~\ref{lem:flip}.
None lies in $P$, since each start is either an occupied source or the
isolated end of its own path.

Take a candidate $v$ of minimum current $\Phi(v)$, reverse its path,
add $v$ to $P$ and remove it from the candidate list. Repeat until $b$
choices have been made or $P$ has the target size. Other candidate
paths are unaffected. At every choice at least $M-\lfloor m/2\rfloor
=\Omega(m)$ candidates remain. For each addition all potentials increase
weakly, and by \eqref{eq:mass} their total increases by $O(\ell m^2)$.
Hence \eqref{eq:massstart} bounds the sum over the remaining candidates
by $O(b\ell m^2)$ even after accounting for the increases in this group.
At each selection we therefore have
\[
        \Phi(v)=O(b\ell m),\qquad U(v)=O(bm),\qquad V(v)=O(b\ell).
\]
Since $Q(2v)\le |P|$, summing \eqref{eq:incr1} and \eqref{eq:incr2}
over the selected vertices proves \eqref{eq:energies}.

\paragraph{Implementation.}
At the start of each group of additions, a constant number of convolutions
suffices to form $Q$, $U=Q*\check{\mathbf 1}_P$,
$V=\mathbf 1_P*f*\check f$ and the costs of all $h$. Find the candidates
and corresponding ends by tracing paths backwards, in $O(n)$ total time.
Maintain the difference counts $B=\mathbf 1_P*\check{\mathbf 1}_P$ and
precompute $F=f*\check f$. When $u$ joins $P$, update each remaining
candidate $v$ using the old tables, as follows.
\begin{align*}
 U_{\mathrm{new}}(v)&=U(v)+2B(v-u)+Q(v+u)+\mathbf 1_P(2u-v),\\
 V_{\mathrm{new}}(v)&=V(v)+F(v-u).
\end{align*}
The first identity follows by summing the change in $Q(v+a)$ over old
$a\in P$ and adding the term at $a=u$, using $v\notin P\cup\{u\}$.
Then update $B,Q$ by counting the new ordered pairs in $O(m)$ time.
There are at most $\lfloor m/2\rfloor$ additions in all groups
combined, so these scans cost $O(m^2)$ in total. There are $O(1+m/b)=O(L)$
groups of additions. The claimed time bound follows from $m^2\le nL$.
Only a constant number of tables of length $n$ are needed outside the
convolution procedure.
\end{proof}

\subsection{Extracting disjoint triples}

\begin{proof}[Proof of Lemma~\ref{lem:sparse}]
Begin the round by applying Lemma~\ref{lem:energy}. Keep the resulting
tables $Q,D$ fixed until the round ends. Maintain $A\subseteq P$ of
available holes and $Y\subseteq X$ of remaining indices, initially
$P$ and $X$. Every insertion consumes two members of $A$. Ignore the
returned hole until the end of the round. Before each batch,
\[
           |A|\ge\lfloor m/2\rfloor-2r\ge m/3,\qquad |Y|>\ell/2.
\]
Write $a=|A|$, $y=|Y|$, and choose the integer
\[
   \tau=\max\left\{1,\left\lceil\frac{4E(P)}{a(a-1)}\right\rceil,
                       \left\lceil\frac{8E(P,X)}{y(a-1)}\right\rceil\right\}
            =O(b).
\]
Call an ordered triple $(i,s,t)\in Y\times A\times A$ good if $s\ne t$ and
\begin{equation}\label{eq:good}
      Q(s+t)\le\tau,\qquad D(x_i+s)\le\tau,\qquad D(x_i+t)\le\tau.
\end{equation}

Let $Q_A^\ne$ count ordered pairs of distinct members of $A$ by sum.
We obtain it by subtracting one at $2s$ for every $s\in A$ from
$\mathbf 1_A*\mathbf 1_A$. Set $D_{A,Y}=\mathbf 1_A*f_Y$. Compute
\begin{equation}\label{eq:score}
 W=\big(Q_A^\ne\mathbf 1_{\{Q\le\tau\}}\big)*f_Y
       -2\big(D_{A,Y}\mathbf 1_{\{D>\tau\}}\big)*\mathbf 1_A.
\end{equation}
For each $h$, $W(h)$ is a lower bound on the number of good triples
of sum $h=x_i+s+t$. The first term enforces the pair condition.
The second term subtracts violations of either mixed condition, possibly
subtracting the same triple twice or subtracting triples already excluded.
Using $\sum_{z\,:\,Q(z)>\tau} Q(z)\le E(P)/\tau$ and the analogous
inequality for $D$, we have
\begin{equation}\label{eq:scoresum}
     \sum_h W(h)\ge ya(a-1)-yE(P)/\tau-2aE(P,X)/\tau
             \ge \tfrac12 ya(a-1).
\end{equation}
Thus a maximising $h$ supports $\Omega(\ell m^2/n)$ good triples.

For this $h$ any index $i$ belongs to at most $\tau$ good triples,
by the first condition in \eqref{eq:good}. Any hole $s$ occurs in the
first hole position at most $\tau$ times, since $x_i+t=h-s$ and the
last condition of \eqref{eq:good} bounds that count. The other position
gives the same bound. Greedily take a maximal collection disjoint in
both indices and holes. Each chosen triple rules out at most $5\tau$
triples, including itself. The batch size is at least
\[
       \Omega\left(\frac{\ell m^2}{nb}\right)
                 =\Omega\left(\frac{\ell m}{L^2}\right),
\]
and is always positive. To implement the greedy choice, scan $i$ and $s$,
compute $t=h-x_i-s$, and test membership and \eqref{eq:good}
in constant time using the fixed tables $Q,D$. Cross off each
selected index and pair. This uses $O(m^2)$ time and needs no list of triples. Perform
the selected insertions by Lemma~\ref{lem:disjoint}.

Each batch takes $\widetilde O(n+m^2)$ time. At most $O(L^2/m)$ batches
are needed in a round, at a total cost of
\[
            \widetilde O(nL^2/m+mL^2)=\widetilde O(nL)
\]
by \eqref{eq:scales}. This includes preparation of the holes. There are
$O(\log(2n))$ rounds per stage and $O(\log(2n))$ stages, since each
stage removes a constant fraction of the remaining prefix. All tables
can be reused, proving the lemma.
\end{proof}

\section{Inserting all but a prescribed set of indices}\label{sec:dense}

\begin{lemma}[Many holes]\label{lem:dense}
Let $L=\lfloor n^{1/3}\rfloor\ge2$ and $p=L^2$. Given a designated set of
$p$ indices, we can realise all the other indices in deterministic
$\widetilde O(nL)$ time and $\widetilde O(n)$ space.
\end{lemma}

The reason for the threshold $p$ is the identity $p^2/n=\Theta(L)$.
With $p$ holes we can already find many sums having $\Omega(L)$ pairs.
When there are more holes we can increase this bound by choosing
the $p$ holes in a short interval.

We use the following properties of an ordering of $G$. In $\Zn$ one can
simply take the ordinary order of the residues. For completeness
Appendix~\ref{sec:groups} constructs the ordering in general.
\begin{enumerate}[label=(\roman*)]
\item For $1\le u\le n$, split $G$ into at most $u$ intervals called cells.
Each cell has size $O(n/u)$. The sum of any two or three cells of this
partition has size $O(n/u)$.
\item If two functions are each supported inside the same cell, one can
compute and store their convolution in $\widetilde O(n/u)$ time and space,
with queries in $\widetilde O(1)$ time.
\item For any interval $I$ in the order and $w\in G$, the set $w-I$ is a
union of $O(\log(2n))$ disjoint intervals, computable in $\widetilde O(1)$ time.
\end{enumerate}
In (ii), the functions are supplied just on the cell. We also use
convolution on the full group as in Section~\ref{sec:sparse}.

\begin{proof}[Proof of Lemma~\ref{lem:dense}]
Let $r$ be the number of indices still to insert, so $m=r+p$ holes
are available. First suppose $r\ge p$. Put $u=\lfloor r/p\rfloor$ and
$W=n/u=\Theta(np/m)$. Choose $p$ holes $S$ in one cell and $p$ remaining
indices $C$ whose labels lie in one cell, possibly a different one.
Both choices exist by the pigeonhole principle. We may scan the entire
input at each batch.

Let $q(w)$ count ordered pairs of distinct members of $S$ of sum $w$.
It is computable by convolution and removal of the diagonal. Write
$K=|\supp q|$ and call a sum $w$ heavy if
\[
                       q(w)\ge \frac{p(p-1)}{2K}.
\]
The heavy sums carry at least half the total mass $p(p-1)$. Since each
$q(w)\le p$, there are $\Omega(p)$ heavy sums. Let $J$ be their set.
Use a full-group convolution here. The function
$\mathbf 1_J*f_C$ counts, for each $h$, the indices
$i\in C$ with $h-x_i$ heavy. Its total is $\Omega(p^2)$ and its support
has size $O(W)$ by (i). Hence at a maximiser $h$ at least $\Omega(p^2/W)$
indices qualify. Also $K=O(W)$, so each relevant $q(h-x_i)$ is
$\Omega(p^2/W)$.

Select qualifying indices up to a limit of
$\lceil p(p-1)/(8K)\rceil$, using all of them if fewer qualify.
Before choosing a pair for any selected index, the number $j$ of previously
chosen pairs satisfies $4j<p(p-1)/(2K)$. Each used hole rules out at most
two ordered pairs of any given sum, so an unused pair exists. This gives
$\Theta(p^2/W)=\Theta(m/L)$ insertions if the limit is also capped at
$\lceil m/L\rceil$. Apply Lemma~\ref{lem:disjoint} and rebuild all
structures for the next batch.

\paragraph{Finding the pairs.}
Scanning all $p$ holes per index can be too expensive. Divide the sorted
list $S$ into $B=\lceil m/p\rceil$ consecutive parts $S_j$ of size at most
$\lceil p/B\rceil$. Their spans $I_j$ in the group order are disjoint.
For each part form the table
\[
 q_j(w)=\#\{(s,t)\in S_j\times S:s\ne t,\ s+t=w\}.
\]
By (ii) this costs $\widetilde O(BW)=\widetilde O(n)$ in total, including
the diagonal correction. Keep the set $T$ of used holes from this batch
in a tree supporting interval counts and point changes in $O(\log(2n))$
time. To find a pair of sum $w$, find a part satisfying
\[
             q_j(w)>|T\cap I_j|+|T\cap(w-I_j)|.
\]
Such a part exists since the left sides sum to $q(w)$ and the right
sides to at most $2|T|<q(w)$. In that part the right side bounds the
number of forbidden pairs, so a scan finds an available pair using a
membership table for $S\setminus T$. This costs
$\widetilde O(B+p/B)$ per query, using (iii). The total per batch is
$\widetilde O(n)$ since $B=O(L)$ and
\[
          (m/L)(B+p/B)=O(m+p^2/L)=O(n).
\]
Here $B\le p$ for $L\ge3$, since $m\le n<(L+1)^3$.
For $L<3$ use individual insertions.

\paragraph{The last indices outside the designated set.}
When $0<r<p$, take any $p$ holes, all $r$ remaining indices and a single
cell $G$. The same heavy-sum argument gives $\Omega(rp/n)=\Omega(r/L)$
qualifying indices and $\Omega(p^2/n)=\Omega(L)$ pairs for each.
Use the same limit from $K$, now capped also at $L$. This yields
$\Omega(r/L)$ insertions, at least one. A direct scan of all $p$ holes
for each selected index costs $O(pL)=O(n)$ in total.

In both regimes every batch removes at least a constant times $r/L$
indices. Thus $O(L\log(2n))$ batches suffice. All structures fit in
$\widetilde O(n)$ words and can be reused between batches.
\end{proof}

\section{Approximating a small set of displacement counts}
\label{sec:blend}

Combining matchings by cutting their alternating components has
precedent in work of Chekuri, Vondr\'ak and Zenklusen
\cite[Appendix~A.1, Theorem~A.2]{ChekuriEtAl2011}.
Grandoni, Ravi, Singh and Zenklusen
\cite[\S4.3]{GrandoniEtAl2014} merge matchings by arranging their
alternating components on a line and cutting the resulting signed
measures. To find the cuts efficiently as the number of colours grows,
we adapt the interval bisection and floating coefficients of Alon
and Graur \cite[\S2, proof of Theorem~1]{AlonGraur2021}.
For a related use of these steps with exact bead counts, see
Hajiaghayi \cite[\S16, Algorithm~12, pp.~60--62]{Hajiaghayi2026}.
Here the columns record signed changes between matchings,
and we bound the cost of exact arithmetic in terms of the support size.

The deficit bound below also follows from a general result of
Balasubramanian, Kalyanasundaram and Velauthapillai
\cite[Theorem~2, p.~3]{BKV2026}. For each displacement $a$
of multiplicity $c_a$ put weight one and fractional value $c_a/n$
on each edge $(p,p+a)$ of colour $a$ in the bipartite graph
of sources and destinations. Each vertex receives total fractional
value $C/n\le1$. Their deterministic polynomial-time rounding
with vertex capacities one loses at most $O(\log(ns))$ edges
of each colour and never exceeds a colour target. For our
running time we need an explicit bound on the cost as both
$n$ and $s$ grow.

\begin{lemma}[Few distinct displacements]\label{lem:blend}
Let $c_1,\ldots,c_s$ be positive integer multiplicities of $s$ distinct
group elements, with $C=\sum_a c_a\le n$. In deterministic time
\[
        O(ns\log(2n))+\widetilde O(s^4)
\]
we can realise all but $O(s\log(2n))$ of these $C$ occurrences,
with distinct sources and destinations. Here $\widetilde O$ suppresses
powers of $\log(2n)$. The space is $O(n\log(2s)+s^3)$ words.
\end{lemma}

\begin{proof}
A permutation assigns one edge $(p,\pi(p))$ at each source $p$.
Colour the edge by its displacement, with one extra colour for dummy
edges of arbitrary displacement. Write $w(\pi)$ for the vector of
colour counts, including the dummy coordinate. We first show how
to combine two permutations $A,B$ on the same $n$ sources, using
$d$ colours in total, to approximate the colour counts
\[
                     \alpha w(A)+(1-\alpha)w(B)
\]
within $O(d\log(2n))$ in $\ell_1$, for a rational $0\le\alpha\le1$
with denominator at most $n$.

Enumerate the sources in the order of the cycles of $B^{-1}A$,
concatenating those cycles. We account explicitly for the last-to-first
transition of every cycle, as emphasised by Chen
\cite[Proposition~7.3 and footnote~1]{Chen2026Budgets}.
A choice of $A$ or $B$ at each source can
cause a repeated destination only when we choose $A$ at $p$ and
$B$ at its successor $B^{-1}A(p)$. In each cyclic binary sequence,
the number of such transitions is at most the number of changes
between consecutive terms in its linear listing. Indeed, a nonconstant
cycle has at least one internal change, and the number of transitions
of either specified type is half the total cyclic changes. Thus a choice
constant on $b$ intervals in the concatenated order has at most $b-1$
repeated destinations.

Start with one interval with weight $\alpha$, meaning that each source
uses fraction $\alpha$ of its $A$-edge and $1-\alpha$ of its $B$-edge.
Integral intervals are frozen permanently. At each level bisect each
fractional interval into nearly equal halves with the same weight,
retaining singletons intact. For each of the $r\le 2d$ resulting
unfrozen intervals $I_j$, form the integral column
\[
 a_j=\#\{\text{$A$-edges by colour on $I_j$}\}
        -\#\{\text{$B$-edges by colour on $I_j$}\}\in\mathbb Z^d.
\]
Replace the weights $\lambda_j\in[0,1]$ so as to preserve
$\sum_j\lambda_j a_j$ exactly and leave at most $d$ fractional
weights. The method is given below. After $\lceil\log_2 n\rceil$
levels every fractional interval is a singleton. Round each of these
at most $d$ weights to an endpoint. This changes the count vector
by at most $2d$ in $\ell_1$. The total number of intervals is
at most $1+d\lceil\log_2 n\rceil$. For each repeated destination
remove one incident chosen edge, then match the vacant sources and
destinations arbitrarily and mark these new edges dummy. Each
replacement costs at most two more units of $\ell_1$ error, as required.

Now build a binary tree on the $s$ colours, splitting the number of
leaves as evenly as possible. A leaf of displacement $a$ uses the
permutation $p\mapsto p+a$. A node of total multiplicity $C_v$ has
target counts $n c_a/C_v$ on its colours and zero dummy count. Merge
its two children with $\alpha=C_{\mathrm{left}}/C_v$. The error at the
node is at most the weighted average of the two child errors plus
$O((s_v+1)\log(2n))$, where $s_v$ counts its leaves. On every
root-to-leaf path the sum of $s_v+1$ is $O(s)$. The root error is
therefore $O(s\log(2n))$. Keep up to $c_a$ real edges of each colour
$a$ and discard all others. Because $nc_a/C\ge c_a$, the number of
missing prescribed occurrences is at most the root error. Attach
indices from the input to the retained edges within each colour.

\paragraph{Exact compression of interval weights.}
Let $A_0$ have columns $a_1,\ldots,a_r$. Add $d$ artificial variables
fixed to the interval $[0,0]$, with columns $I_d$. Start with those
columns as a basis $U$, and write $P=[I_d\ A_0]$. Process each real
variable $j$ once. Increase it while changing the basis coordinates
at rates $-U^{-1}a_j$ until some moving coordinate first reaches its
bound. A coordinate already at a bound and moving out of its interval
blocks the step at time zero. If $j$ reaches $1$, freeze it outside the
basis. Otherwise choose a blocking basis coordinate $i$ with nonzero
rate, replace basis column $i$ by $a_j$, and freeze the old coordinate
outside the basis. In a tie take any of these choices. The new basis
is nonsingular because the blocking rate is nonzero. The weighted
column sum stays unchanged. After the $r$ steps every nonbasic
coordinate is integral, leaving at most $d$ fractional ones.

For bit complexity use an integer pivot tableau as in
von Stengel~\cite[\S3.5, (3.17)]{vonStengel2007}.
Maintain $D=\det U$ and $Z=D U^{-1}P$,
initially $D=1$ and $Z=P$. On a basis replacement let $j$ now
denote the entering column index in $P$. The update is
\[
   D'=Z_{ij},\qquad Z'_{ik}=Z_{ik},\qquad
   Z'_{ak}=\frac{D'Z_{ak}-Z_{aj}Z_{ik}}{D}
                         \quad(a\ne i).
\]
The identities follow by expressing every column of $P$ in the new
basis. All divisions are exact since $Z'$ is integral. Entries of
$D,Z$ are determinants of $d$-by-$d$ matrices with entries bounded
by $n$ in absolute value, so they use $O(d\log(2n))$ bits.

Let $Q$ be the common denominator of the weights at the start of
this level. At each step all nonbasic variables are either still at
their original weights or frozen at a bound. The weighted column
sum and the nonbasic contribution thus both have denominator dividing
$Q$. Cramer's rule gives the current basic weights with common
denominator $Q|D|$. To implement an update, compare candidate
blocking times by cross multiplication and express the resulting
weights over $Q|D'|$, with the old $D$ if there is no replacement.
These conversions use exact integer divisions. Passing the final
common denominator to the next level gives only
$O(d\log^2(2n))$ bits after $O(\log(2n))$ levels. This argument bounds
all comparison and update intermediates as well, since each is formed
from a constant number of sums and products of these integers.

There are $O(d^3)$ integer operations per level. Multiplication and
division of $b$-bit integers take $\widetilde O(b)$ bit operations
\cite[Ch.~1]{BrentZimmermann2010}. Thus a merge, including
$O(n)$ work per level for forming columns, costs
$O(n\log(2n))+\widetilde O(d^4)$. Across the tree
$\sum_v(s_v+1)^4=O(s^4)$. Evaluating the tree depth first stores
$O(\log(2s))$ permutations simultaneously. The tableau uses $O(d^3)$
words, plus $O(d^2\log(2n))$ words for the weights, absorbed by
$O(n+d^3)$. This proves the claimed bounds.
\end{proof}

\section{Choosing the indices to leave until last}\label{sec:assemble}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For bounded $n$ we may use the insertion algorithm directly. Otherwise
set $L=\lfloor n^{1/3}\rfloor$ and $p=L^2$ as before. Let $f(v)$ be the
input multiplicities. Within each value $v$, number its occurrences
from $1$ to $f(v)$. Sort all indices by these occurrence numbers,
breaking ties arbitrarily. The number of indices through level $c$ is
\[
             F(c)=\sum_{v\in G}\min\{f(v),c\}.
\]
The increments count the values with at least $c$ occurrences and
are nonincreasing. Set
\[
             c_*=\max\{c\in\{0,\ldots,L\}:F(c)\ge Lc\}.
\]
The inequality holds for all levels up to $c_*$ by concavity. We leave
a prefix of length $m_0=\min\{F(c_*),p\}$ until last. This prefix
satisfies Lemma~\ref{lem:sparse}. Indeed, if $1\le m\le m_0$ and
$c=\lceil m/L\rceil\le c_*$ then $F(c)\ge Lc\ge m$, so the first
$m$ occurrences use only levels up to $c$. If $c>c_*$ then even the
whole reserved prefix uses only levels up to $c_*$.

If $c_*=L$, the prefix has length $p$, so Lemma~\ref{lem:dense} realises
its complement. If $c_*<L$, then
\[
      F(c_*)\le F(c_*+1)<L(c_*+1)\le p.
\]
Every index outside the prefix comes from a value of multiplicity
at least $c_*+1$, and there are fewer than $L$ such values. Use
Lemma~\ref{lem:blend} on the complement. Since $L^4\le nL$ and
$L^3\le n$, the time is $\widetilde O(nL)$ and the space
$\widetilde O(n)$. Insert the $O(L\log(2n))$ missed indices by
Lemma~\ref{lem:insertion}, spending $O(n)$ time each. If the prefix
is empty, use the forced last slot when one index is left.

Now Lemma~\ref{lem:sparse} completes the reserved prefix whenever it is
nonempty. Computing the order and $c_*$ by sorting and counting takes
$O(n\log(2n))$ time. The overall time is $\widetilde O(n^{4/3})$ and
the space is $\widetilde O(n)$ words.
\end{proof}

\section{Lists with frequent values}
\label{sec:cut-correction}

If a small set accounts for enough labels, we can start with
just this set and gradually reduce its allowances. A trajectory
of prescribed steps suggests edges to remove. A segment that
closes up permits a replacement without increasing the number
of holes. We decompose the trajectory at several scales so that
the work to detect such a segment is commensurate with the
number of useful edges it contains.

\begin{theorem}\label{thm:limited-high}
Let $1\le L\le n$ be integral. Write $f_x$ for the input counts
and suppose the labels have sum zero. If a set $Y$ of at most
$L$ values has
\[
                    h=\sum_{x\in Y} f_x\ge n/L,
\]
the instance can be solved in expected $\widetilde O(nL)$ time
and $\widetilde O(n)$ space. In particular, we can take
any $2\le L\le n$ if at least half the occurrences have
multiplicity at least $\lceil n/L^2\rceil$.
\end{theorem}

\begin{proof}
Count and sort the values, taking for $Y$ the $L$ most
frequent, or the whole support if smaller. For the last assertion
either we can take $L$ values of the specified multiplicity or
we can take all of them. Set $\nu_x=f_x/h$ on $Y$, zero
elsewhere, and define the allowances
\[
                   g_x(B)=f_x+\lceil B\nu_x\rceil .
\]
Start with a permutation in which every displacement is the same
element of $Y$. First reduce the assigned counts $c_x$ to the bounds
$g_x(n)$ in a preliminary phase. Then, starting with $B=n$, while
$B>L$ put $D=\lceil B/2\rceil$. Reduce the counts from bounds
$g_x(B)$ to bounds $g_x(D)$ and replace $B$ by $D$.
Once $B\le L$ there are
at most $B+|Y|\le 2L$ extra edges. Delete them and complete by
individual insertions.

\paragraph{One phase.}
Write $\lambda=\lceil\log_2(2n)\rceil$. In the preliminary
phase take $B=D=n$. Throughout a phase put
\[
  e_x=(c_x-g_x(D))_+,\qquad e=\sum_x e_x,\qquad
  r=\lceil e/(3L)\rceil.
\]
Use only occurrences in deficit relative to $g_x(D)$ for
insertions. Thus $e_x$ never increases. With $m$ holes there
are $m+e+\sum_x g_x(D)-n\ge D$ deficit occurrences.
While $e>0$, call $x$ active if $e_x\ge r$ and let $A$ be the
set of assigned sources of active values. When $r=1$, simply delete an edge
at an active value and repeat.

Suppose $r\ge2$. Outside the preliminary phase we have
$e_x\le (B-D)f_x/h+1$ at an active value. Summing $e_x-1$
over active values loses at most $L(r-1)$ from $e$, since
excess is confined to $Y$. As $D\ge B-D$ and $c_x\ge f_x$
at active values,
\begin{equation}\label{eq:cut-hits}
 \frac{D|A|}n\ \ge\ \frac{e-L(r-1)}L
     \ \ge\ \frac{2e}{3L}\ >\ 2(r-1).
\end{equation}
In the preliminary phase $D=n$ and $|A|\ge e-L(r-1)$ suffice.

Take the first $D$ deficit indices in a list, with labels
$x_1,\ldots,x_D$, and let $\sigma$ be a permutation completing
the current assignment. From each $p_0\in G$ define a trajectory
\[
              p_j=\sigma^{-1}(p_{j-1}+x_j),\qquad 1\le j\le D.
\]
Give each step weight one if its head is in $A$, zero otherwise.
A step of weight one is a target visit. There are exactly $D|A|$
target visits over all starts since each step is a permutation.
To draw one uniformly choose $j$ and $p_j\in A$ independently and
uniformly. We can trace backwards by $p_{i-1}=\sigma(p_i)-x_i$.

\paragraph{Using the steps.}
A step $p\to q$ to an occupied source $q$ permits placing its
specified label at $p$ with destination $\sigma(q)$. We use
two kinds of updates.
\begin{enumerate}[label=(\roman*)]
\item Take vertex-disjoint simple cycles of occupied vertices
or simple paths from free sources through occupied vertices.
Delete the old edges at the heads of all steps, then place
the steps as above. The occupied destinations and the number
of holes stay unchanged.
\item On a simple path of occupied vertices containing at
least $r/2$ targets, take the segment from its first target to
target number $\lceil r/2\rceil$. Delete the old edges at all
vertices of this segment, then place its steps. This adds one hole
and removes at least $r/2$ target edges.
\end{enumerate}
Each operation uses distinct step indices from one trajectory.
If it removes $z$ target edges, the decrease in $e$ is at least
$\min\{z,r\}$, since every target value has excess at least $r$
and the inserted labels were in deficit. In particular every new
hole, including the single deletions for $r=1$, decreases $e$ by
at least $e/(6L)$. Thus the number of new holes over
all $O(\lambda)$ phases is $\widetilde O(L)$.

\paragraph{Assigning visits to levels.}
Let $k=\lceil\log_2 D\rceil$. Use a binary tree on $2^k$
leaves. The first $D$ leaves are the steps in order, and any
remaining leaves are empty paths at $p_D$. At level $i$ above
the leaves a block covers $b_i=2^i$ leaves. Each block passes
a simple path between its endpoints to its parent, possibly
a path of length zero.

At a leaf remove a loop if present, assigning it to that leaf.
At every higher block,
concatenate the two simple paths and erase loops in order with
a stack. Assign all erased steps to this block, retaining each
step's original label index. These steps form a union of closed
walks with equal indegree and outdegree at every vertex, both at
most two since the children passed simple paths. If their total
weight is $w>0$, update (i) can decrease $e$ by at least
$\min\{r,w/2\}$.

Indeed, add weight-zero loops so every participating vertex has
indegree and outdegree two. For each vertex take a left copy
as tail and a right copy as head. The resulting bipartite
multigraph has degree two. Alternating around its even cycles
splits the directed edges into two permutations. Take the heavier
permutation, discard padding loops and delete every step into
a free source. No weight is lost by those deletions since free
sources lie outside $A$. What remains is a disjoint union of
cycles on occupied vertices and paths starting at free vertices,
as required.

For the root's surviving simple path, treat its steps as a single
further block at level $k+1$, with $b_{k+1}=2^{k+1}$. If its
weight is below $r$, leave those visits unassigned. Otherwise
assign them to this block. Cut the steps entering free sources.
If the initial segment of occupied vertices has weight at least
$r/2$, use (ii). Otherwise dropping that segment leaves weight
at least $r/2$ on disjoint paths from free sources, so use (i).
Either way the decrease is at least $r/2$.

\paragraph{Sampling a scale.}
Sample one uniform target visit. Independently sample a maximum
level $I$ in $\{0,\ldots,k+1\}$ with
\[
     \Pr(I\ge i)=\min\{1,\tau/b_i\},\qquad \tau=nL/e .
\]
This needs only a uniform integer in $[1,e\,2^{k+1}]$, comparing
it to $nL\,2^{k+1-i}$. Inspect the blocks containing the visit
through level $I$. If it is assigned at one of these levels,
apply the update of its block. Otherwise make no change.

Since we know a vertex on the sampled step, all positions in
a block are found by forward and backward traversal. All the
simplifications inside a block cost $O(b_i(1+\log b_i))$, using
a stack and marks to erase loops. Even recomputing from scratch
at each level, the work is $\widetilde O(b_I)$, and
\[
              \mathbb E b_I\le \sum_{i=0}^{k+1} b_i\Pr(I\ge i)
                                      \le(k+2)\tau .
\]
At most $n(r-1)$ visits are unassigned, less than half the total by
\eqref{eq:cut-hits}. Thus some level $i$ receives a fraction
$\alpha\ge1/(2(k+2))$ of all visits. Over all trajectories it has
at most $4nD/b_i$ blocks. At least half the level's weight lies in
blocks of weight
\[
                    w\ge\frac{\alpha b_i|A|}{8n},
\]
since lighter blocks together weigh at most $\alpha D|A|/2$.
A sampled visit in one of these blocks yields a gain of at least
$\min\{r,w\}/2$ if $I\ge i$. As $b_i\le4D\le4n$,
\eqref{eq:cut-hits} implies $\min\{r,w\}=\Omega(\alpha b_i/\tau)$.
A positive gain is also at least one. Thus the decrease $G$ satisfies
\[
    \mathbb E G\ge
    \Omega\left(\alpha\min\{1,\tau/b_i\}
                   \max\{1,\alpha b_i/\tau\}\right)
      =\Omega(\alpha^2)=\Omega(1/\lambda^2).
\]
The algorithm need not identify this level in advance.

\paragraph{Accounting.}
At each phase build lists of assigned sources by value with
inverse indices, a random-access list of deficit occurrences
and a permutation $\sigma$ completing the assignment. Maintain
them in constant time per changed edge after ordering any deficit
indices to be deleted from largest to smallest. Use swaps with
the last entry for deletion. In (i) the newly free
end of each path takes the former free start's place in
the completion. In (ii) the new hole takes the destination
of the first vertex. Scan the at most $L$ values of $Y$
to identify the active ones. Sample a uniform target by
cumulative counts using the list of the selected value.
For temporary structures clear only entries that have been
touched.

Since $\tau\ge L$, the full trial cost including scans has
conditional expectation $\widetilde O(nL/e)$ and hence is at most
$\widetilde O(nL/e)$ times the conditional expected gain.
This covers also the direct deletions when $r=1$.
A decrease by $G$ reduces the harmonic potential
$\sum_{j=1}^e 1/j$ by at least $G/e$. Thus summing over trials
bounds the expected work in the phase by $\widetilde O(nL)$.
One may first sum up to a bounded stopping time and then use
monotone convergence. The number of phases and the individual
insertions at the end preserve this bound. The algorithm uses
$\widetilde O(n)$ space since $D\le n$. This proves the theorem.
\end{proof}

\section{Exchanging several labels in one batch}\label{sec:routing}

An exchange replaces a currently assigned label by a pending one.
Our next algorithms use walks of such exchanges and then fill
several holes at once. All of these algorithms test the
combinatorial conditions for their updates, so the randomness
affects only the cost of obtaining a witness.

Keep both the current partial bijection $\pi$ and its inverse
in arrays, updating them in constant time per changed edge.
Thus one can follow a path forwards via $v\mapsto h-\pi(v)$
as well as backwards via the destination owner. An assigned label is
$\pi(p)-p$ at its source $p$. There are $m$ free sources $H$ and $m$
unused destinations $R$. In this section we may maintain assigned
multiplicities instead of indices. Whenever a final matching has the
correct counts, a linear scan restores the input indices within each
value.

Throughout the randomised construction write
$\lambda=\lceil\log_2(2n)\rceil$. Assume $n$ sufficiently large,
using individual insertions for bounded $n$.

\subsection{Exchanges and reflection paths}

The elementary exchange at a hole $t$ replaces the edge incident with
destination $t+x$ by the new edge $(t,t+x)$, returning its former label
to the list. This is the same local update as the transition after
equation~(3) of del Lungo, Marini and Mori~\cite[p.~2660]{DelLungoEtAl2009},
after negating one coordinate. We will use sequences of these exchanges
and a common reflection to finish many sequences simultaneously.

\begin{lemma}[One exchange with a specified set of indices]\label{lem:trade}
Let $x$ be a value to place, and suppose there are $a>0$ eligible
assigned occurrences. In expected time $O(n^2/(ma))$ one
can place $x$ and remove a uniform eligible occurrence, keeping the
number $m\ge1$ of holes unchanged.
\end{lemma}

\begin{proof}
Choose independently a uniform $h\in G$ and $z\in R$, and put $t=h-z$.
The destination $q=t+x$ is uniform in $G$. Repeat until its old edge
is eligible. Since $z$ is unused and $q$ is occupied, $z\ne q$.
In $D_h$ the vertex $t$ has indegree zero. Removing the accepted
edge preserves this, even if it shortens the path starting at $t$.
Reverse that path. This leaves $t$ free and the only possible newly
occupied destination is $z$, so $q$ is still unused. Place $x$ at $(t,q)$.
For fixed $h$ the original path was uniform among the $m$ paths, so
its mean length was at most $n/m$. Deletion can only shorten it.
Conditioning on acceptance multiplies the bound by at most $n/a$,
which also covers the expected number of draws. Keep free sets in
arrays with inverse indices to permit constant-time sampling and changes.
\end{proof}

A \emph{walk} from a hole $t=p_0$ uses new labels $x_1,\ldots,x_{d+1}$.
For $1\le j\le d$ it encounters occupied destinations
\[
             q_j=p_{j-1}+x_j,\qquad p_j=\pi^{-1}(q_j).
\]
Its endpoint for the purpose of batching is the group element
$w=p_d+x_{d+1}$. The case $d=0$ is allowed. A repeated $p_j$ can be
removed by erasing the intervening loop and its labels. This preserves
the endpoint. We will work with walks having distinct $p_0,\ldots,p_d$.

\begin{lemma}[Exchanges]\label{lem:route}
For a walk from a free $p_0$, each intermediate destination
$q_j$ can be taken from its old owner $p_j$ by $p_{j-1}$, using
label $x_j$ and freeing $p_j$. This leaves a free $p_d$ to
complete the walk by a reflection using the endpoint $w$.
\end{lemma}

Indeed, all the destinations are distinct since the intermediate
vertices are distinct, and after step $i$ the new free source is
$p_i$.
In Section~\ref{sec:virtual} we also allow occupied starts.

\subsection{Randomly changing the set of holes}

Use the unnormalised Fourier transform of Appendix~\ref{sec:convolution}.
A nontrivial character sums to zero over $G$. The randomised steps below
use the Fourier transform only in their analysis.

\begin{lemma}[Distribution of the holes]\label{lem:mixholes}
For $1\le m\le n$ we can change the realisation on the same
indices in expected $\widetilde O(n)$ time. The resulting holes
$H$ are coupled to $J=16m\lceil\log_2(2n)\rceil$ independent
uniform samples from $G$. With probability at least $1-n^{-6}$
the samples contain $H$ and
\begin{equation}\label{eq:flat}
     \max_{\chi\ne 1}\left|\sum_{s\in H}\chi(s)\right|
                      =O(\sqrt{m}\log(2n)).
\end{equation}
When $m\le 2\sqrt n$ we can include on the same event
\begin{equation}\label{eq:dif}
               \max_{z\ne 0}|H\cap(H+z)|=O(\log^2(2n)).
\end{equation}
The constants are absolute. Empty maxima are zero.
\end{lemma}

\begin{proof}
Perform $J$ steps. At each step draw $h\in G$
and $s\in H$ independently and uniformly and reverse the path ending
at $s$. By Lemma~\ref{lem:flip}, this replaces $s$ by the path start
$t$. Conditional on $h$ and the past, $t$ is uniform on $h-R$.
After averaging over $h$, $t$ is uniform on $G$ given the past.
The mean time per step is $O(n/m)$ by disjointness. Maintain the
two free sets as in Lemma~\ref{lem:trade}.

Fix a nontrivial character and let $Z_j$ be its sum over the holes
after $j$ steps. The conditional expectation of $Z_j$ is
$(1-1/m) Z_{j-1}$. Hence
\[
  Z_J=(1-1/m)^J Z_0+
      \sum_{j=1}^J(1-1/m)^{J-j}\big(Z_j-(1-1/m)Z_{j-1}\big).
\]
The first term has magnitude at most $m e^{-J/m}$. The summands
are martingale differences bounded in magnitude by
$3(1-1/m)^{J-j}$, and the sum of the squared bounds is $O(m)$.
Apply the bounded-differences inequality~\cite{Azuma1967} to the real
and imaginary parts and take a union bound over the characters.
This gives \eqref{eq:flat}, even with $\sqrt{\log(2n)}$ in place
of $\log(2n)$.

Store the holes in $m$ slots and put $t$ in the slot of $s$.
The probability that some slot is never replaced is at most
$m(1-1/m)^J$. Otherwise the final set lies in the $J$ samples of $t$,
which are independent uniform group elements because their conditional
laws are uniform.

For \eqref{eq:dif} assume $m\le 2\sqrt n$. For $z\ne0$, the directed edges $v\to v+z$ split into
at most three matchings by alternating along each cycle and using a
third matching for the last edge of an odd cycle. In one matching the
probability of seeing both ends of at least $j$ edges in the samples is
at most
\[
               \binom nj (J/n)^{2j}\le (eJ^2/(jn))^j.
\]
Use $J^2/n=O(\log^2(2n))$, take $j$ a sufficiently large
multiple of $\log^2(2n)$, and sum over all $z$. Increasing the constants
for bounded $n$ gives the simultaneous probability bound.
\end{proof}

\paragraph{Averaging differences.}
We record one more bound for later use. Fix a set $D$ of size
$d$ with $md=O(n)$ before preparing the holes. Put $\Delta_H(v)=|H\cap(H+v)|$ for $v\ne0$, and
$\Delta_H(0)=0$. With probability $1-o(1)$, for $\nu$ uniform on $D$ we have
\begin{equation}\label{eq:flow-pair}
    \|\Delta_H*\nu\|_\infty
            =\widetilde O(1/d+m^2/n).
\end{equation}
To see this, fix one translate of $-D$. On the $J$ sample indices draw a directed
edge for each ordered pair of different indices whose samples differ
by an element of this translate. Conditional on the sample at one
index, its outdegree is binomial with mean at most $Jd/n=O(\lambda)$,
and the same holds for its indegree. Thus all degrees are $O(\lambda)$
with high probability, simultaneously for all translates. The probability
of $j$ disjoint directed edges for a given translate is at most
\[
           \binom{J^2}j(d/n)^j\le (eJ^2d/(jn))^j.
\]
Take $j$ a sufficiently large multiple of $\lambda+J^2d/n$ and apply
a union bound. Greedily extracting disjoint edges shows that the
number of edges is $O(\lambda j)$. Each ordered pair of distinct
holes with a difference in the translate is counted at least once.
Dividing by $d$ proves \eqref{eq:flow-pair}.

\subsection{Selecting a common reflection}

We use the following counting lemma. Each candidate has an endpoint,
a starting hole and a list of resources it would consume. For example,
a new label available once is one resource. We allow a separate list of
conflicts such as pairs of walks using a common old edge.

\begin{lemma}[Packing endpoints]\label{lem:pack}
Suppose $H$ satisfies \eqref{eq:flat}.
Let $U\subseteq H$ with $|U|=\Omega(m)$. Take one candidate at
each of $e>0$ distinct endpoints $w\in E$. Each uses at most
$\rho\ge1$ resources, including its starting hole outside $U$.
A resource is used by at most $D$ candidates. For any additional
unordered pairs of candidates that conflict, let $K_*$ bound
the number of triples
\[
  (h,\{w,w'\})\quad\text{with a conflicting pair and } h-w,h-w'\in U.
\]
If \eqref{eq:dif} holds and there are at most $K$ such pairs, one
may take $K_*=O(K\log^2(2n))$.

For a common $h$ one can select a family with $h-w\in U$,
no repeated resource and no conflict, of size at least
\begin{equation}\label{eq:pack}
       \Omega\left(\frac{me/n}
       {\rho\log^2(2n)+\rho mD/n+K_* /(me)}\right).
\end{equation}
One trial finds such a family with probability bounded below by an
absolute constant. It scans $U$ once and tests candidates greedily.
\end{lemma}

\begin{proof}
For fixed $h$ call $w$ eligible when $h-w\in U$. Let $N_h$ count
eligible endpoints, so $\sum_h N_h=e|U|$. Draw $h$ as the sum of
independent uniform elements of $E$ and $U$, giving probability
$N_h/(e|U|)$. With probability at least $3/4$,
$N_h\ge e|U|/(4n)$.

For resource $v$, let $E_v$ denote its endpoints and $d_v(h)$ the number
of those eligible at $h$. By $U\subset H$, Parseval's identity and
\eqref{eq:flat},
\[
  \sum_h d_v(h)^2\le
     \|\mathbf 1_{E_v}*\mathbf 1_H\|_2^2
       \le \frac{m^2|E_v|^2}{n}
           +O(m\log^2(2n))|E_v|.
\]
We have $\sum_v |E_v|\le \rho e$ and $|E_v|\le D$.
When \eqref{eq:dif} holds, each additional conflicting pair $w,w'$
is simultaneously eligible for at most
$|H\cap(H+w-w')|=O(\log^2(2n))$ choices of $h$, justifying the stated
choice of $K_*$. If $C_h$ is
the number of conflicting pairs among eligible endpoints, including
resource conflicts, this proves
\[
  \mathbb E[C_h/N_h]=\frac{\sum_h C_h}{e|U|}
    =O\left(\rho\log^2(2n)+\rho mD/n+\frac{K_*}{me}\right).
\]
With probability at least $3/4$ the ratio is at most four times this
bound.

Both events hold with probability at least $1/2$. Scan the eligible
endpoints in uniformly random order, keeping an endpoint whenever it is
compatible with the previously kept ones. For the analysis, consider the
first
\[
           z=\max\{1,\lfloor N_h^2/(16(N_h+2C_h))\rfloor\}
\]
positions of this order. If $z>1$, the expected number of conflicts
within these positions is
$C_h z(z-1)/(N_h(N_h-1))\le z/8$.
With conditional probability at least $3/4$, at least $z/2$ vertices
survive the greedy scan, since each rejection requires a conflicting
pair. If $z=1$ the first vertex always survives. This proves
\eqref{eq:pack}. Neither $C_h$ nor $K$ needs to be computed. Enumerate
the eligible endpoints by scanning $u\in U$ and testing $h-u\in E$
by array lookup. The holes used as $u$ are distinct because the
endpoints are distinct.
\end{proof}

In applications we test compatibility by marking the used labels,
holes and occupied destinations, without constructing the conflict graph.
The starting holes can always be separated from $U$ at a constant
loss by keeping candidates from the $\lceil m/2\rceil$ starts with the
most candidates and taking the remaining holes as $U$.

Whenever we use a probabilistic preparation and test for a batch of
guaranteed size, a failed trial still leaves a valid partial realisation.
Reversals preserve all multiplicities. If preparation includes exchanges,
we retain the updated pending list. We may repeat from that state. All success
probabilities are conditional on the state before preparation. Only
the size and disjointness of the resulting batch need to be tested.
Equivalently, one can accept any nonempty batch if its expected
progress suffices, as quantified below.

\subsection{Starting a walk at a reflected unused destination}
\label{sec:virtual}

The holes $H$ and unused destinations $R$ can be prepared
\emph{simultaneously} by Lemma~\ref{lem:mixholes}. For fixed
$h$, a uniform terminal hole $s$ gives a uniform start $h-z$,
$z\in R$. On the inverse assignment this is the same reversal
with uniform terminal $z$. In particular \eqref{eq:flat} holds
on both sides with high probability. Throughout this section,
prepare both sides, then fix the partial assignment before
choosing a new reflection $h$. We will use the points of $h-R$
as possible starts. We do not change the matching when choosing
$h$. This order lets us average a walk over translates of $-R$
even when the transition rule depends on the matching.

\begin{lemma}[Two reflections]\label{lem:two-reflections}
Fix $h$ and put $T_0=h-R$. Consider walks as in
Lemma~\ref{lem:route}, but allow their starts $t=p_0\in T_0$
to be occupied. The intermediate steps visit occupied destinations
$q_i=p_{i-1}+x_i$ with old owners $p_i$ for $1\le i\le d$.
The endpoint is $w=p_d+x_{d+1}$. Assume that all vertices
$p_0,\ldots,p_d$ are distinct within and across the walks.

For a walk mark the terminal holes of all path components in the
original $D_h$ meeting its vertices $p_0,\ldots,p_d$. Pair the
walks with distinct $u\in H$ such that $u+w$ has a common value
$k$. Require that none of the paired $u$ is marked by any of
the walks. Then in time $O(n+\sum(d+1))$ we can gain at least
half as many placements as there are walks. We use the first
$d$ new labels of every walk in place of its $d$ old labels,
and the last label of each walk that gains a placement.
\end{lemma}

\begin{proof}
A free source $v$ gives a terminal vertex of $D_h$, and an
unused destination $h-v$ gives an initial vertex. We call either
of these a vacancy at $v$. An isolated vertex has both. Reversing
a path exchanges the two kinds of vacancies at its ends.

First delete the old edges at $q_1,\ldots,q_d$ for all walks.
Put $(p_{i-1},q_i)$ with the new label for $2\le i\le d$.
Thus every $p_d$ with $d>0$ is now a free source. All starts
$t$ still have indegree zero in $D_h$, since $h-t$ was originally
unused. Reverse the paths starting at the $t$. These paths are
disjoint and the reversals free all the $t$. The only destinations
that can become occupied are the originally unused $h-t$.
In particular, for every walk with $d>0$, $q_1$ is still unused.
Place $(t,q_1)$ with label $x_1$ for each such walk.

Every $p_d$ now has a vacancy. This includes $d=0$, since
then $p_d=t$ was freed. For $d>0$ a free source that ceased
to be free in the reversal acquired an unused destination
$h-p_d$. This destination was occupied just before the reversal,
so it cannot be one of the then unused $q_1$.

Every arc changed so far lies within the union of the original
components meeting some $p_i$, including the starts. Indeed the
new arc for $q_i$ goes to $h-q_i$, the old neighbour of $p_i$.
Thus the paired $u$ are still holes in untouched components,
separate from all the $p_d$. A current path contains at most
two distinct $p_d$ since all are at ends. Keep one walk per
such path and reverse it if necessary to make the chosen $p_d$
a free source. There are at least half as many choices as original
walks. Complete their last steps by Lemma~\ref{lem:disjoint} at
reflection $k$, using the pairs $(u,p_d)$. We made a constant
number of scans of disjoint paths. This proves the time bound.
\end{proof}

\begin{lemma}[Avoiding marked holes]\label{lem:virtual-pack}
Let $H$ satisfy \eqref{eq:flat}. Suppose there are $e$ candidates
as in Lemma~\ref{lem:two-reflections}, with distinct endpoints
and at most $b=o(m)$ marked holes each, where $be=O(n)$ up to
logarithmic factors. Each candidate is individually valid.
Use Lemma~\ref{lem:pack} with $U=H$ and with the start as an
ordinary resource, dropping the requirement that the start be
a hole outside $U$. Include all conflicts on vertices and labels,
either as resources or in $K_*$. If
\[
  \rho=\widetilde O(1),\qquad mD=\widetilde O(n),\qquad
  K_*=\widetilde O(me),
\]
a trial finds $\widetilde\Omega(me/n)$ compatible walks with
constant probability, satisfying the condition on partners in
Lemma~\ref{lem:two-reflections}.
\end{lemma}

\begin{proof}
For each shift $k$ first discard eligible endpoints marking
their own partner $k-w$. This discards at most $be=o(me)$
incidences over all shifts. The shift in Lemma~\ref{lem:pack}
is sampled with probability proportional to the original number
$N_k$ of eligible endpoints. Thus with probability $1-o(1)$
at least half remain.

Next forbid one eligible walk to mark the partner of another.
For $z\in G$ put
\[
 d(z)=\#\{(w,u):w\in E,\ u\in H,\ w-u=z\},
\]
and let $f(z)$ count just those pairs in which $w$ marks $u$.
The new conflicts over all shifts number at most
$\sum_z f(z)d(z)$. Indeed if $w$ marks $u$ paired with $w'$,
then $w-u=w'-(k-w)$. Put $\alpha=me/n$. Since $0\le f\le d$,
splitting at $d(z)=2\alpha$ gives
\[
 \sum_z f(z)d(z)\le 2\alpha be+
       4\sum_z (d(z)-\alpha)^2=\widetilde O(me).
\]
Here the variance estimate is Parseval applied with
\eqref{eq:flat} for $-H$. The proof of Lemma~\ref{lem:pack} now
applies with these additional conflicts. A random-order scan
checks marks in both directions, testing each proposed partner
against earlier marks and conversely. Precompute the terminal
hole of every path of $D_h$ by one scan.

All the positive lower bounds on the number of walks in this
lemma and below give at least one walk on success, even when
the expression in the bound is below one. Indeed the sampled
shift has at least one eligible endpoint. Keeping at least
half after self-mark deletion still leaves one, as does a
maximal greedy selection. The same rounding applies to the
gain in Lemma~\ref{lem:two-reflections}.
\end{proof}

\paragraph{Averaging walks.}
Let $A$ be a nonnegative matrix indexed by $G$, chosen before
a uniform $h$. Suppose its column sums are at most $a$, and each
row has squared norm at most $\eta$. Then
\begin{equation}\label{eq:virtual-energy}
 \mathbb E_h\|\mathbf1_{h-R}A\|_2^2
       \le \frac{m^2a^2}{n}+O(m\lambda^2)\eta .
\end{equation}
For each column the corresponding coordinate is a convolution
with $\mathbf1_R$ evaluated at $h$. Its mean is at most $ma/n$.
The variance by \eqref{eq:flat} is at most $O(m\lambda^2/n)$
times the squared norm of the column. Sum over the columns.
For a fixed label sequence and any permutation $\sigma$
completing the assignment, the walk from $t=h-z$ obtained using
$\sigma^{-1}$ at every step has uniform positions when $h$ is
uniform, for any fixed $z$. Its transition matrices are
permutations. Randomising the labels independently of $h$ gives
doubly stochastic matrices, and discarding some trajectories
can only decrease their entries.

\subsection{Walks from sampled labels}\label{sec:walks-sharp}

For now let $\lambda^5<m\le n/\lambda^5$ and
$1\le Q\le n/m$ be arbitrary integers. Write $N=mQ$.
We draw $Q$ independent walks from each of the $m$ starts in
$T_0=h-R$. We use $j=16\lambda$ initial labels from a pool $X$
of at least $\Omega(m)$ indices. All draws are independent and
uniform from this pool. Write $\mu$ for their distribution on
values and suppose, for a parameter $d\le n$, that
\begin{equation}\label{eq:walk-spectrum}
       \#\{\chi:|\widehat\mu(\chi)|>2/3\}=O(n/d).
\end{equation}
After the $j$ steps the
destination distribution from any one starting point has squared
norm $O(1/d)$. Indeed each addition replaces a squared norm $y$ by at most
$4y/9+O(1/d)$ by Parseval, since each exceptional coefficient
of a probability distribution has magnitude at most one. Each
application of $\sigma^{-1}$ preserves the norm. This question
is related to robust mixing as in
Ganapathy~\cite[Definitions~1.2--1.3 and Theorem~2.5]{Ganapathy2007}.
Here we allow exceptional characters and reducible chains.

\begin{lemma}[Short sampled walks]\label{lem:virtual-short}
Assume \eqref{eq:walk-spectrum} with $d=\Omega(Q)$. With
constant probability a trial gains $\Omega(mN/(n\lambda^5))$
placements at a cost of expected $\widetilde O(n)$ time and
$\widetilde O(n)$ space. Each chosen walk uses at most $j$ indices
of $X$. We may limit the number of chosen walks to any given
integer $b\ge1$, obtaining a gain of
$\Omega(\min\{b,mN/(n\lambda^5)\})$ on success. Once the number
$W$ of chosen walks is known, we may reject the batch before
using any indices of $X$, or execute it for a gain of at least
$\lceil W/2\rceil$ placements.
\end{lemma}

\begin{proof}
Prepare both sets of vacancies and fix $\sigma$ before drawing
$h$. Stop each walk at the destination of its $j$th step.
Let $A$ be the matrix of endpoint probabilities, one row per
starting point of $G$. For the counts $Z(w)$ of endpoints,
conditional independence followed by \eqref{eq:virtual-energy}
gives
\[
  \E\sum_w Z(w)^2\le N+Q^2\E_h\|\mathbf1_{h-R}A\|_2^2
       \le N+O\left(\frac{N^2}{n}+\frac{Q^2m\lambda^2}d\right)
       =O(\lambda^2N).
\]
Discard any walk repeating a label index or visiting an unused
destination \emph{strictly before} its last step. The first loss
is an expected fraction $O(j^2/m)=o(1)$. Averaging over $h$,
the second costs at most $jm/n=o(1)$ in expectation. Erase loops
on the source sequence, preserving the start and the last source,
hence the endpoint. Keep one walk per distinct surviving endpoint.
By Markov's inequality and Cauchy--Schwarz, with constant probability
there are $\Omega(N/\lambda^2)$ such walks.

Use all source vertices and label indices as resources. The load
of a resource counts walks using it at least once, even before
discards and erasures. Conditional on $h$, the expected number
of visits to a source at each time is at most $Q$ by double
stochasticity, and the expected number of draws of a given index
at each time is $N/|X|=O(Q)$. Thus each expected load is at
most $O(jQ)$. For a fixed resource its use indicators are
independent across walks. The exponential moment bound gives
simultaneous load $O(jQ+\lambda)=O(\lambda Q)$ with high
probability. At most $j$ holes are marked per walk.
The denominator in \eqref{eq:pack} is $O(\lambda^3)$
since $\rho=O(\lambda)$ and $mQ\le n$. The additional conflicts
from marks in Lemma~\ref{lem:virtual-pack} have total over shifts
$O(me\lambda^2)$ for $e$ distinct endpoints, using $e\le n$
and $O(\lambda)$ marks. Apply that lemma, limit the number of
walks as required and use Lemma~\ref{lem:two-reflections}. At most a factor
two is lost in the last step. Enumerating all samples and checking
all conditions takes $\widetilde O(n)$ time and space, in addition
to preparing the vacancies.
\end{proof}

\subsection{A near-linear bound for dense supports}\label{sec:dense-support}

\begin{lemma}[Realising all but a prescribed number of labels]
\label{lem:partial-walk}
Fix a set of $S\ge1$ input indices, with maximum multiplicity at
most $F$ among these indices, where $1\le F\le S$.
Let the integers $1\le r\le n$ and $L\ge1$ satisfy $nF\le rLS$.
Without any sum condition, we can realise all but $r$ labels
in expected $\widetilde O(n^2L/S)$ time and $\widetilde O(n)$ space.
\end{lemma}

\begin{proof}
While $m>r$, use uniform ordered hole pairs whenever $16m>S$
or $m\lambda^5>n$. The telescoping estimate in the proof of
Theorem~\ref{thm:random} charges these initial insertions
$O(n^2/S+n\lambda^5)$ in expectation. Once $m\le\lambda^5$,
individual insertions down to $r$ cost $O(n\lambda^5)$.

In the remaining range, start each trial by collecting a fresh pool
of $\lfloor m/4\rfloor$ pending indices. Apply Lemma~\ref{lem:trade}
once for each, placing any pending label outside the pool and accepting
precisely the assigned indices from the fixed set. Eligibility can be
tested by index since the proposed old occurrence is uniform.
Keep each returned index pending. At least $S-m$ indices are eligible
at each draw, so collecting the pool costs expected $O(n^2/S)$.

Let $\nu$ be the value distribution of a uniform index in the fixed set.
By Parseval, at most $16nF/S$ characters have
$|\widehat\nu(\chi)|>1/4$. For every other character the conditional
mean at each draw has magnitude at most
$(1/4+1/16)/(1-1/16)=1/3$, since at most $m\le S/16$ indices
are missing. The bounded-differences inequality applied to the
centred real and imaginary parts, followed by a union bound, gives
\eqref{eq:walk-spectrum} with $d=S/F$ with probability $1-o(1)$.

Take $Q=\min\{\lfloor n/m\rfloor,\lfloor S/F\rfloor\}$.
Then $Q\le d$ and $n/(2L)\le mQ\le n$. By
Lemma~\ref{lem:virtual-short} with limit $m-r$, the trial gains
$\Omega((m-r)/(L\lambda^5))$ placements with conditionally constant
probability. Keep unused and returned indices pending. Test the gain alone and restore the old assignment on failure. Copying it takes
$O(n)$ time and space. At each dyadic scale of $m-r$ the expected
number of trials is $O(L\lambda^5)$. Each costs expected
$\widetilde O(n^2/S)$ and temporary storage can be reused.
\end{proof}

\begin{theorem}\label{thm:dense-support}
Let $S$ be the number of distinct input values. A zero-sum instance
can be realised in expected $\widetilde O(n^2/S)$ time and
$\widetilde O(n)$ space. In particular, if $S=\Omega(n)$ then the
expected time is $\widetilde O(n)$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:partial-walk} to one representative of
each input value with $F=L=1$ and $r=\lceil n/S\rceil$.
Complete by individual insertions and the sum condition in
$O(nr)$ time.
\end{proof}

\subsection{A first uniform bound}

The two preceding algorithms already give a short proof of
an improvement on the deterministic exponent. The Lean proof
of the fifth-root bound uses this construction for the base
case, with a larger value of $L$.

\begin{corollary}\label{cor:quarter}
A zero-sum instance of order $n$ can be solved in expected
$\widetilde O(n^{5/4})$ time and $\widetilde O(n)$ space.
\end{corollary}

\begin{proof}
Take $L=\lceil n^{1/4}\rceil$. If at least half the input
occurrences have multiplicity above $L^2$, apply
Theorem~\ref{thm:limited-high}, since $L^2\ge n/L^2$.
Otherwise take the $S\ge n/2$ occurrences of multiplicity
at most $L^2$ in Lemma~\ref{lem:partial-walk}. With
$r=\min\{n,2L\}$ and $F=\min\{S,L^2\}$ we have
$nF\le rLS$. Complete the assignment by individual insertions
and the sum condition.
\end{proof}

\section{The uniform expected time bound}\label{sec:extension}

The rest of the algorithm proves the $\widetilde O(n^{6/5})$
bound of Theorem~\ref{thm:sharper}. We take
\[
  \Lambda=\lambda^\beta,\quad T=\lceil n^{1/5}\rceil,\quad
  L=T\Lambda^{10},\quad M=\lceil n/L^2\rceil,\quad U=M/L^2
\]
where $\lambda=\lceil\log_2(2n)\rceil$ and $\beta\ge200$ is
a sufficiently large absolute integer. Thus $n=\Theta(T^5)$,
$M=\Theta(T^3/\Lambda^{20})$, $U=\Theta(T/\Lambda^{40})$
and $U/L=O(\Lambda^{-50})$. In comparisons with integers,
nonintegral thresholds are interpreted literally.

With at least $n/2$ occurrences of multiplicity at least $M$,
we can use Theorem~\ref{thm:limited-high}. Indeed there are either
$L$ values of such multiplicity or a set of fewer than $L$
values with combined multiplicity at least $n/2$. Suppose now
that at least $n/2$ occurrences have multiplicity at most $M$.
This ensures that we have many different labels available.

In the final range of longer walks we take
\[
 Q=\lceil n/(mL)\rceil,\qquad N=mQ=\Theta(n/L),\qquad j=16\lambda .
\]
Our aim is to gain $\widetilde\Omega(m/L)$ placements in a trial
taking $\widetilde O(n)$ expected time. The previous section
achieves this when we have access to a pool of labels whose
walks spread over at least order $Q$ destinations. Suppose that a
constant fraction of all occurrences have multiplicity at most
$F$, where $L^2\le F\le M$. Set
\[
       v=F/L^2,\qquad d=\lfloor n/F\rfloor,\qquad
       m_a=\max\{2L,\lceil F/L\rceil\}.
\]
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Part & Number of holes & Main step\\
\midrule
Initial assignment & $n$ down to $m_a$ & Random pairs and short walks\\
Longer walks & $m_a$ down to $O(L)$ & Extend by flows or paths in a quotient\\
Correction & $O(L)$ & Replace temporary labels and finish\\
\bottomrule
\end{tabular}
\end{center}

Short walks will spread over order $d$ destinations, enough when
$m\ge m_a$. For smaller $m$ the missing factor is at most
$O(Q/d)=O(v)$. To gain that factor we reserve indices before
starting, filling their places temporarily with copies of other
labels. Sections~\ref{sec:flow} and~\ref{sec:continue-sharp}
give the walk extension assuming the reserves. Section~\ref{sec:template-correct}
shows how to remove the extra copies and Section~\ref{sec:reserve-sharp}
gives the complete construction, including the choice of $F$.

\subsection{Starting the construction}\label{sec:prefix}

\begin{lemma}\label{cor:virtual-early}
Suppose an input list of length $n$ has $\Omega(n)$ occurrences
at values of multiplicity at most $F$, where $L^2\le F\le M$.
With no condition on the sum, we can realise all but
$m_a=\max\{2L,\lceil F/L\rceil\}$ occurrences in expected
$\widetilde O(nL)$ time and $\widetilde O(n)$ space.
\end{lemma}

\begin{proof}
Take the specified $S=\Omega(n)$ indices, reducing $F$ to $S$
if necessary. Since $m_aL\ge F$, Lemma~\ref{lem:partial-walk}
with $r=m_a$ and parameter $\lceil Ln/S\rceil=O(L)$ suffices.
\end{proof}

\subsection{Continuing walks by a flow}\label{sec:flow}

We will extend a collection of walks by using repeated copies of
a few displacements. At each destination we impose a capacity
on the total number of visits and a smaller bound on the number
of walks ending there. We give the network and algorithm first,
then derive the cut bounds for the actual demands.

\paragraph{Available steps.}
For a nonempty set $D$ of allowed values, take $g_0\in D$.
Start with just $g_0$ in $D_0$. While possible adjoin a
$g\in D$ whose difference $g-g_0$ lies outside the signed
sums of the previously selected differences, with coefficients
in $\{-1,0,1\}$. Every subset sum of the selected nonzero
differences is distinct, so $|D_0|\le1+\lambda$. With
$V=\{\pm(g-g_0):g\in D_0\}$, we have $0\in V$ and
$D-g_0\subseteq\lambda V$, using $kV$ for sums of $k$ terms.
The table of signed sums can be updated by two shifts and
a union at each selection. A breadth-first search in the
undirected graph with steps $V$ gives the order of the
generated subgroup and a list of its elements in order of
distance. These operations take $\widetilde O(n)$ time and space.

If $|\lambda V|=\Omega(d)$, every $d\le s\le|\langle V\rangle|$
satisfies
\begin{equation}\label{eq:flow-ball}
       |kV|\ge s\quad\text{for some}\quad k=O(\lambda s/d).
\end{equation}
Indeed, if $kV$ has not covered the subgroup, take a shortest
path of length $k$ from zero. Balls of radius $\lambda$ centred
at depths $0,2\lambda+1,4\lambda+2,\ldots$ through depth
$k-\lambda$ are disjoint subsets of $kV$. Their total size
suffices for a sufficiently large multiple of $\lambda s/d$.

\paragraph{The network.}
Fix a permutation $\sigma$ completing the assignment.
The allowed transitions on destinations are the permutations
\[
             P_g(q)=\sigma^{-1}(q)+g,\qquad g\in D_0 .
\]
For $A\subseteq G$ put
$\partial A=\{q\in A:P_g(q)\notin A\ \text{for some }g\in D_0\}$.
For $v\in V$ we have
$|A\mathbin{\triangle}(A+v)|\le 4|\partial A|$. Indeed,
$|A\mathbin{\triangle} P_g(A)|\le 2|\partial A|$ for each $g\in D_0$,
and $P_gP_{g_0}^{-1}$ is translation by $g-g_0$. The triangle inequality
therefore gives
\begin{equation}\label{eq:flowboundary}
          |A\mathbin{\triangle}(A+v)|\le4k|\partial A|
                    \qquad(v\in kV).
\end{equation}

The passage from generators to a word in \eqref{eq:flowboundary} is
the usual translation estimate for a Cayley graph. See, for example,
Pittet and Stankov~\cite[Lemma~4.4]{PittetStankov2022}, who credit
Gromov. Here the boundary on the right is for the directed maps $P_g$.

Let $f_0(q)$ be an integral supply of starting walks at each
destination, of total mass at most $F$, and choose integral
capacities $1\le B\le C$.
Create two vertices $q^-,q^+$ for each destination, a source and a
sink. Use the following arcs.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Arc & Capacity\\
\midrule
Source to $q^-$ & $f_0(q)$\\
$q^-$ to $q^+$ & $C$\\
$q^+$ to $P_g(q)^-$, for each $g\in D_0$ & $F$\\
$q^+$ to sink & $B$\\
\bottomrule
\end{tabular}
\end{center}
An integral flow of value $F_0\le\|f_0\|_1$ exists if for all
$A\subseteq G$ we have
\begin{equation}\label{eq:cutcriterion}
 f_0(A)\le \|f_0\|_1-F_0+B|A|+(C-B)|\partial A|.
\end{equation}
Indeed, consider a cut of capacity less than $F_0$ and let $A$
be the set of destinations with $q^-$ on the source side.
Moving $q^+$ to the sink side for $q\notin A$ cannot increase
the capacity. For $q\in\partial A$ the vertex $q^+$ must be
on the sink side to avoid cutting a transition of capacity $F$.
So the capacity is at least
$\|f_0\|_1-f_0(A)+B|A|+(C-B)|\partial A|\ge F_0$,
a contradiction. Apply the max-flow min-cut theorem
\cite{FordFulkerson1956}, in its integral directed form
\cite[\S1]{FordFulkerson1957}.

\begin{lemma}[Cost of finding a partial flow]\label{lem:partialflow}
Let $F$ bound the total supply and let $1\le F_0\le F$ be
an integer. In $\widetilde O(n+FC)$ time and $\widetilde O(n)$
space we can find at least $F_0/2$ units of integral
flow whenever a flow of value $F_0$ exists. Otherwise the procedure
may report failure.
\end{lemma}

\begin{proof}
Use the blocking-flow algorithm of Dinitz~\cite{Dinitz1970}, stopping
when the requested value is reached. Our bound on the explored part of the network
in each phase parallels the local blocking-flow argument of Orecchia
and Zhu~\cite[Lemmas~4.1, 4.3 and 4.4 in the preprint]{OrecchiaZhu2014}.
We give the analysis for this directed network with split vertices.
Call an arc $q^-\to q^+$ a gate. Among integral flows of value
$F_0$, choose one minimising the sum of all arc flows. It has no
cycles of positive flow. Decompose it into unit paths. Every used
gate has positive flow to the sink at $q^+$. Otherwise the sink arc
there, of capacity $B\ge1$, would allow us to end one path early,
giving a flow of the same value and smaller total arc flow.
Thus at most $F_0$ gates are used, so the sum of
all path lengths is $O(F_0C)$. This also bounds the sum of the flows
over all arcs.

The current flow in the algorithm has the same property. By conservation,
an unused gate has zero flow on all arcs entering its input or leaving
its output. Whenever a
gate first acquires positive flow, a shortest augmenting path reaching
its output has an available arc directly to the sink and must take it.
Augmentations never decrease the flow on a sink arc. Consequently the
current sum of arc flows is also $O(F_0C)$, stopping as soon
as the integral flow reaches $\lceil F_0/2\rceil$.
As long as its value is smaller, subtracting the current flow
from the chosen flow gives a residual flow of value at least
$F_0/2$ and total arc flow $O(F_0C)$, using reverse arcs
for negative differences. Decomposition shows the shortest
augmenting path has length $O(C)$. A blocking phase
strictly increases this distance, so there are $O(C)$
phases. One may report failure if the distance exceeds $20C$.
Indeed each flow has at most $CF_0$ units on gates and at most
$CF_0$ on transitions, and at most $2F_0$ on source and sink arcs
together.

Each phase explores only $\widetilde O(F)$ arcs. Store only source
arcs of positive capacity. Compute distances
by breadth-first search, never expanding the sink layer. Stop
at depth $20C$ and report failure if the sink has not been reached. There are at most $F$ initial destinations with positive
supply and at most $F$ gates currently used. From the input of an
unused gate, the sink can be reached in two steps. Consequently
every shortest augmenting path uses at most one unused gate, at
its end. Even the breadth-first search visits only the supplied or
used destinations and a bounded number of layers of their neighbours,
since an unused gate has no incoming positive flow to follow backwards.
More explicitly, if the sink distance is $d_*$, an unused gate
input appears no earlier than layer $d_*-2$. The supplied or
used destinations have only $O(F\lambda)$ neighbours, counting
reverse arcs, since the transitions are permutations. There
can thus be at most $O(F\lambda)$ unused inputs at layer
$d_*-2$. Expanding their outputs at layer $d_*-1$ costs at
most $O(F\lambda^2)$ further arcs. Inputs seen later cannot
have their outputs expanded. The same bound holds when
truncating the search before reaching the sink. Index transition flows
by $(q,g)$ in an $O(n\lambda)$ table. The reverse transition at
$r$ for $g$ uses the entry at $q=P_g^{-1}(r)=\sigma(r-g)$.
Use array timestamps so that
no scan of all $n$ vertices is needed between phases.

For clarity, a depth-first search for blocking flow keeps a current
outgoing arc at each vertex of the level graph. Skips and backtracks
cost linear time in the explored arcs, since a saturated arc or an arc
to a dead end can be skipped for the rest of the phase. Successful
path augmentations take $O(C)$ time each, and there are at most $F$
in total by integrality. The network itself takes $\widetilde O(n)$
words.

Decompose the resulting integral flow into unit paths by following
and decrementing positive flows, keeping a stack of vertices
and their stack positions. On revisiting a vertex erase the cycle
from the stack, keeping the decrements. At the sink the stack
gives a simple path. Each traversed arc spends one unit of flow
and a current-arc pointer at each vertex skips depleted arcs only
once. This takes $\widetilde O(n+FC)$ time. Each destination
has at most $C$ visits and at most $B$ endings. Since at most
$F$ gates were used, the sum of all visits is at most $FC$.
\end{proof}

\subsection{Continuing the sampled walks}\label{sec:continue-sharp}

Suppose that $L^2\le F\le M$ and set
\[
  v=F/L^2,\qquad d=\lfloor n/F\rfloor,\qquad
  m_a=\max\{2L,\lceil F/L\rceil\}.
\]
In this section $2L<m\le m_a$ and we use $Q,N$ fixed for this range in
Section~\ref{sec:extension} and $j=16\lambda$. In particular
\[
  \tfrac12 L^2\le d\le M,\quad
  Q\le M,\quad Q\ge d/2,\quad
  R_0=\lceil Q/d\rceil=O(Lv/m),\quad v\le U=M/L^2.
\]
Indeed $m_a>2L$ forces $F>2L^2$, so
$m\le\lceil F/L\rceil\le 3F/(2L)$ and $Q\ge d/2$.
We may need up to $R_0$ times as many distinct endpoints as
the first $j$ steps alone guarantee. Two kinds of reserves
let us cover this factor.

\begin{lemma}\label{lem:virtual-cont}
Take pools $X,Z$ of $\Omega(m)$ distinct values each, one
available index per value in a pool, with $m|Z|=O(n)$.
Assume $X$ satisfies \eqref{eq:walk-spectrum} for $d$ as above.
Suppose one of the following is also available.
\begin{enumerate}[label=(\roman*)]
\item There is a set $D_0$ of $O(\lambda)$ values with
$\lceil v\rceil\lambda^{50}$ copies each. For $g_0\in D_0$
and $V=\{\pm(g-g_0):g\in D_0\}$ we have
$|\langle V\rangle|\ge M$ and $|\lambda V|=\Omega(d)$.
\item The values of $X$ lie in a coset $a+K$ containing all but
$r$ of the assigned labels, where $r(j+R_0)=o(n)$. We have at least
$m$ lists of length $R_0$ with entries $g_i$ whose projected
partial sums
\[
             \sum_{i=1}^l(g_i-a)+K,\qquad 0\le l\le R_0,
\]
are distinct within each list.
\end{enumerate}
All the reserves use separate occurrence indices. In expected
$\widetilde O(n)$ time and $\widetilde O(n)$ space a trial gains
between zero and $\lceil m/L\rceil$ placements, with gain
$\widetilde\Omega(m/L)$ with constant probability. We use at most
$j$ indices of $X$, one of $Z$ and, in (ii), one list per
chosen walk. As for short walks, we may inspect the number $W$
of chosen walks before using any reserved occurrences and either
reject the batch or gain at least $\lceil W/2\rceil$ placements.
In (i) one set $D_0$ with the indicated copies suffices per batch.
\end{lemma}

\begin{proof}
Prepare the vacancies using also \eqref{eq:flow-pair} for $Z$.
Fix a completion $\sigma$, take $h$ uniform and draw the $N$
initial walks as before. Use the first $j$ destinations as
intermediate steps, \emph{including} the $j$th, and later append a
label from $Z$ at the very end. Discard walks repeating an index,
or meeting any unused destination among these steps, losing
an expected $o(N)$ by the preceding argument.

Write $B_y$ for the number of visits to destination $y$ among
the first $j$ steps. For each fixed time the matrix of destination
probabilities has squared row norms at most $1/|X|$. This holds
at the first step by distinctness and at every later one by
double stochasticity. Thus, by \eqref{eq:virtual-energy} and the
second moment calculation in Lemma~\ref{lem:virtual-short},
summing over the $j$ times by Cauchy--Schwarz,
\begin{equation}\label{eq:first-visits}
        \E\sum_y B_y^2=\widetilde O\big(N(1+Q/|X|)\big).
\end{equation}
We will find $\Omega(N)$ continuations, each of length
$O(R_0\lambda^{12})$, without reusing an initial walk. If $B'_y$
counts the visits during continuation and $Z_y$ the numbers
ending at each destination just before the append, we require
\begin{equation}\label{eq:late-visits}
  \sum_y (B'_y)^2=\widetilde O(N R_0^2),
  \qquad \sum_y Z_y^2=\widetilde O(N).
\end{equation}
All estimates are required together with constant probability.

\paragraph{Case (i).}
Take the counts at the $j$th destinations as supplies $f_0$ for
the network of Section~\ref{sec:flow}. We show a cut inequality
with a small additive loss. Put $s_i=\min\{2^i d,Q\}$ up to the
first $b$ with $s_b=Q$. If $Q\le d$ then $b=0$,
$s_0=Q$ and the smoothing sum below is empty. The initial
squared row norm $O(1/d)$ is already $O(1/Q)$ in this case.
For $1\le i\le b$ let
$f_i=f_{i-1}*\rho_i$ with $\rho_i$ uniform on the first $s_i$
vertices in the breadth-first order from zero in $V$. Disjoint
balls give \eqref{eq:flow-ball} since $|\lambda V|=\Omega(d)$,
so these vertices lie in $k_i V$ for $k_i=O(\lambda s_i/d)$.
All smoothing distributions are fixed before drawing $h$.

For each $i$, the $j$-step matrix followed by convolution
with $\rho_1*\cdots*\rho_i$ has squared row norms $O(1/s_i)$.
For $i=0$ use \eqref{eq:walk-spectrum}, and otherwise use that
the last distribution has maximum $1/s_i$. Thus
\[
  \E\|f_i\|_2^2\le
 N+O\left(\frac{N^2}{n}+\frac{Q^2 m\lambda^2}{s_i}\right).
\]
Indeed, before discarding, each sample contributes a translated
probability vector of squared norm at most one. For different
samples use conditional independence and \eqref{eq:virtual-energy}
for the mean vector. Discards only decrease the coordinates.
By Markov's inequality and a union bound we can assume
$\|f_i\|_2^2\le \lambda^4 NQ/s_i$ simultaneously, with failure
probability $o(1)$.

For $A\subseteq G$, Cauchy--Schwarz and \eqref{eq:flowboundary}
give
\[
 \begin{split}
 f_0(A)&\le \sqrt{|A|}\,\|f_b\|_2+
       \sum_{i=1}^b \sqrt{4k_i|\partial A|}\,\|f_{i-1}\|_2\\
   &\le \lambda^2\sqrt{N|A|}
              +O\big(\lambda^{7/2}\sqrt{N R_0 |\partial A|}\big)\\
   &\le N/8+\lambda^6 |A|+
                   (R_0\lambda^{10}-\lambda^6)|\partial A|.
 \end{split}
\]
The middle line uses $s_i\le 2s_{i-1}$, the last
$2xy\le x^2+y^2$ after rescaling. With at least $7N/8$
initial walks retained, \eqref{eq:cutcriterion} therefore holds for
$F_0=\lceil N/2\rceil$ at sink capacity $\lambda^6$ and gate capacity
$C=R_0\lambda^{10}$. Use transition capacity $N$.
Lemma~\ref{lem:partialflow} with $F=N$ as a supply bound
and $F_0=\lceil N/2\rceil$ supplies at least $N/4$ integral paths. Keep those with at most $16C$ visits each, discarding
also paths that meet an unused destination. At most $N/16$
are long by the total visit bound $NC$, and at most
$mC=o(N)$ meet unused destinations. There remain $\Omega(N)$.
At each destination, match the remaining paths starting there to
distinct initial walks ending there and concatenate. The gate and
sink bounds give \eqref{eq:late-visits}. The cost is
$\widetilde O(n)$ since $R_0=O(U)=O(L)$.

\paragraph{Case (ii).}
Independently for each sample choose a uniform list and a uniform
length in $\{0,\ldots,R_0\}$, continuing with that prefix.
Discard the walk if any destination, from the first through the
end of the continuation, is unused or has an old displacement
outside $a+K$. The expected fraction lost over $h$ is at most
$(j+R_0)(m+r)/n=o(1)$.

For a fixed start $t$ and list, the displacement condition
ensures that at continuation time $l$ the destination belongs to
\[
             t+a+\sum_{i=1}^{l}(g_i-a)+K .
\]
This includes time zero, the last initial destination.
At every $l$, the corresponding row of surviving probabilities
has squared norm $O(1/d)$, since each step after the initial
walk applies a permutation and can only delete mass.
The rows for the different times have disjoint supports. Thus
the matrix for the final destination before appending has squared
row norms $O(1/(dR_0))=O(1/Q)$. This first holds for a fixed
list after averaging over lengths and then by convexity over
lists. Column sums are at most one. By \eqref{eq:virtual-energy}
we obtain $\E\sum_y Z_y^2=\widetilde O(N)$.

For the total visits in continuation, the sum of the corresponding
matrices has column sums at most $R_0$ and squared row norms
$O(R_0/d)$ by the same disjointness. Each surviving walk
visits each such destination at most once, so the diagonal
contribution to the second moment is at most $N R_0$. Hence
\[
 \E\sum_y (B'_y)^2
    \le N R_0+O\left(\frac{N^2 R_0^2}n+
                       \frac{mQ^2\lambda^2 R_0}{d}\right)
    =\widetilde O(N R_0^2).
\]
This gives \eqref{eq:late-visits} by Markov's inequality.

\paragraph{Common conclusion.}
Keep the estimates in \eqref{eq:first-visits} and
\eqref{eq:late-visits} up to suitable constant factors. For
$B_y^{\rm tot}=B_y+B'_y$, we have
\[
  \sum_y (B_y^{\rm tot})^2=
        \widetilde O\big(N(Q/|X|+R_0^2)\big)
        =\widetilde O(N L^2).
\]
Indeed $Q/|X|=O(M/L)=O(LU)$ and $U=O(L)$. Discard all walks
visiting a destination with old owner in $T_0$. By
Cauchy--Schwarz the fraction discarded out of the original $N$
is at most
\[
 \frac{\sqrt{m\sum_y (B_y^{\rm tot})^2}}{N}
      =\widetilde O\left(\sqrt{1/|X|+R_0^2/Q}\right)=o(1),
\]
since $R_0^2/Q=O(M/L^4)=O(1/T)$.
Erase loops on the remaining walks and append independent
uniform choices from $Z$.
The expected sum of squared endpoint counts is at most
$N+\sum_y Z_y^2=\widetilde O(N)$ by double stochasticity.
At most $\sum_y(B_y^{\rm tot})^2$ pairs share a visited destination.
For two resulting endpoints $w,w'$, the count of shifts for which
they are distinct and both eligible is $\Delta_H(w-w')$. Fixing
all appended choices except one and using \eqref{eq:flow-pair} for
$Z$ therefore bounds the expected conflicts summed over shifts by
\[
    \widetilde O\big(N L^2(1/|Z|+m^2/n)\big)
              =\widetilde O(mN),
\]
since $|Z|=\Omega(m)$, $m\ge L$ and $mL^2=O(n)$.

Take one candidate per surviving endpoint. With constant
probability we have $\widetilde\Omega(N)$ endpoints and
$K_*=\widetilde O(mN)$. As resources use the start, the
individual indices of $X$ and $Z$, and in case (ii) the identity
of the list. All have load $\widetilde O(Q)$ with high probability
by the exponential moment bound for independent draws, as each
pool has size $\Omega(m)$. The bound for $X$ and the lists holds
even before selecting the survivors. No internal source can be
a start since we excluded all of $T_0$. Conflicts at internal
sources are the same as those at visited destinations. Each walk
marks $O(R_0\lambda^{12})=o(m)$ holes since $U/L=O(\Lambda^{-50})$.
The number marked times the number of endpoints is
$\widetilde O(NL)=\widetilde O(n)$. Thus
Lemma~\ref{lem:virtual-pack} finds $\widetilde\Omega(m/L)$
compatible walks with constant probability.

Cap the number of walks at $\lceil m/L\rceil$. In (i) we now
need in total at most
$16\lceil m/L\rceil R_0\lambda^{10}\le\lceil v\rceil\lambda^{50}$
internal labels from $D_0$. Assign different reserved copies
to different uses, including repeated uses within a single walk.
Lemma~\ref{lem:two-reflections} completes the batch. All the
sampling and scanning uses $\widetilde O(n)$ time and space
since $NR_0=\widetilde O(n)$. All estimates affect progress
only. We can return an empty batch if any required combinatorial
condition fails.
\end{proof}

\subsection{Removing extra copies by sampling target visits}
\label{sec:template-correct}

\begin{lemma}\label{lem:template-correct}
Given a partial assignment with $L\le m\le 2L$ holes, write $f_x$
for the original count of each value and $c_x$ for its assigned count.
Suppose that at least $n/4$ input occurrences have multiplicity at most $M$.
For some $L^2\le F\le M$, put $v=F/L^2$. There are at most
$L/64$ values with $c_x>f_x$, each with $f_x\ge F$ and
$c_x-f_x\le v\lambda^C$ for a fixed constant $C\ge0$.
Then a zero-sum instance can be completed in expected
$\widetilde O(nL)$ time and $\widetilde O(n)$ space.
\end{lemma}

\begin{proof}
Write $e_x=(c_x-f_x)_+$ and $e=\sum_x e_x=\widetilde O(Lv)$.
Use only labels in deficit relative to $f_x$ for insertions. Thus
none of the $e_x$ increases. There are $m+e$ deficit occurrences.
Stop as soon as $e\le L$. Delete one edge for each extra copy and
finish by individual insertions. We will have $m=O(L\lambda)$
throughout.

\paragraph{First labels and preparation.}
Start each round by obtaining a pool $X$ of
$p=\lfloor L/4\rfloor$ distinct available values. Use
Lemma~\ref{lem:trade} once per value, placing a deficient
occurrence outside the pool and reserving the returned occurrence.
Take as eligible the assigned occurrences with $f_x\le M$ and
$e_x=0$, excluding the placed value and values already in $X$.
There are at least
\[
           n/4-(m+e)-(L/64+p+1)M=\Omega(n)
\]
eligible occurrences, so these trades take $O(n)$ expected time.
They preserve the excesses. The pool will supply an extra step
before each path.

Now prepare the unused destinations $R$ by Lemma~\ref{lem:mixholes}
applied to the inverse assignment. Use \eqref{eq:flat},
\eqref{eq:dif} and \eqref{eq:flow-pair} for
the uniform law on $X$. The last proof applies with $R$ in place
of the holes since $mp=O(n)$ and $X$ is fixed before preparation.

\paragraph{Targets and templates.}
Use at most $K=\lceil U\rceil$ trials per round. At each trial
put $P=r=\lceil e/L\rceil$. Choose active values $x$ and a set
$B_x$ of their old sources as targets. Write $B=\bigcup_x B_x$,
using $B_x=\varnothing$ for inactive values. Choose $P$ templates,
each an ordered list of $D$ available occurrences, with disjoint
indices outside the pool $X$. All these choices are made afresh at
each trial. For a fixed trial take $D=\lfloor U\rfloor\le T$
and activate exactly the values with $e_x\ge r$. We have
$PD\le 2eD/L\le 2e/\Lambda^{10}=o(e)$, so there are
enough occurrences.

For each active value take
$|B_x|=\lfloor F\min\{1,e_x/v\}\rfloor$.
This lies between $1$ and $f_x$ since $F/v=L^2$ and $f_x\ge F$.
We have $D|B_x|=\widetilde\Theta(M e_x)$ by $UF/v=M$ and
$e_x=\widetilde O(v)$. Inactive values have combined excess
at most $L(r-1)/64<e/64$. Since $M=\Theta(n/L^2)$
and $r=\Theta(e/L)$, this gives
\begin{equation}\label{eq:templates-size}
                        LD|B|/n=\widetilde\Theta(r).
\end{equation}

\paragraph{Trajectories into the targets.}
Write $\sigma$ for any permutation completing the assignment.
A template $x_1,\ldots,x_D$ determines a trajectory from each
$p_0\in G$ by
\[
        p_j=\sigma^{-1}(p_{j-1}+x_j),\qquad 1\le j\le D.
\]
At each time $j$ the map $p_0\mapsto p_j$ is a permutation.
Thus a template has exactly $D|B|$ visits to targets at positive
times over all starts. Sample a uniform visit by choosing a uniform
template $i$, a uniform time $j\in\{1,\ldots,D\}$ and a uniform
$p_j\in B$ independently. Trace back to $p_0$ using
$p_{l-1}=\sigma(p_l)-x_l$, then compute all positions and retain
the prefix through its last target.

Several situations permit immediate progress.
\begin{enumerate}[label=(\Alph*)]
\item If a free source occurs before the last target, take the
segment from the last such source to that target. Erase loops to
obtain a simple path. From the free source, each step takes the
destination of the next vertex with its prescribed label. The
final target is freed. This reduces $e$ by at least one and
preserves the set of occupied destinations.
\item Otherwise all vertices of the prefix are occupied. If some
closed segment contains a target, decompose it into simple directed
cycles and choose one containing a target. Replace the old edges
on that cycle by the prescribed steps. Again $e$ decreases by
at least one and the occupied destinations are unchanged.
\item In the remaining case erase loops. No target is lost.
If there are at least $r$ positive-time target visits, take the
segment from the first of these targets to the $r$th. Delete the
old edges at all vertices of the segment, then put each step's
label at its starting vertex using the former destination of the
following vertex. This creates one additional hole and reduces $e$
by at least $r$. Indeed, each active value has excess at least
$r$, so all $r$ target visits count even when their values coincide.
This case can arise only if $r\le D$.
\end{enumerate}
The steps retained in each case use a subsequence of the original
occurrences. After (A) or (B) continue the round if trials remain.
After (C) end the round. Only (C) increases the hole count,
and each such change reduces $e$ by at least $e/L$. Hence there
are $O(L\lambda)$ changes of type (C), proving the bound on $m$.

\paragraph{Grouping paths by the number of targets.}
If no immediate change applies, the trajectory is a candidate.
Write $c$ for its number of positive-time visits to targets, so
$1\le c<r$. Its class is the power of two $\tau$ with $\tau\le c<2\tau$.
Keep the simple path through its $\tau$th positive-time target.
Call this the core path. All its vertices are occupied.
Fix deterministic choices in these rules,
so the class and path depend only on the template and start.

For a fixed class $\tau$, let $A_i$ be the set of starts of core
paths in that class for template $i$, and put $a=P^{-1}\sum_i |A_i|$.
The sets need not be enumerated, since one trajectory suffices to
test membership. If immediate changes have probability below $1/2$,
some class is sampled with probability $\Omega(1/\lambda)$. Fix
any such class for the analysis. Since sampling a visit gives
weight $c$ to each candidate, \eqref{eq:templates-size} gives
\[
      a=\Omega\left(\frac{D|B|}{\tau\lambda}\right),\qquad
      A_{\max}=\max_i |A_i|\le \frac{D|B|}{\tau},\qquad
      \frac{ma}{n}=\widetilde\Omega(r/\tau).
\]

\paragraph{Adding a step before the core path.}
Write $u$ for the sampled core start. Draw an independent uniform
$x\in X$. Prepend the step from $w=\sigma(u)-x$ to
$u$ with label $x$. Discard the trial if $w$ lies on the core
path. For each core path this loses at most $(D+1)/p=o(1)$
probability. The new start $w$ may be a free source.

Let $E_{i,x}$ be the set of starts $w$ of the resulting paths for
template $i$ and first choice $x$, and put
\[
                     a'=\frac1{Pp}\sum_{i,x}|E_{i,x}|.
\]
For fixed $x$, the map $u\mapsto w$ is bijective before discarding.
Thus $a'\ge (1-o(1))a$. Conditional on this class and keeping the
trial, the sampled triple $(i,x,w)$ has probability within a
factor two of $1/(Ppa')$ at every $w\in E_{i,x}$ because the
weights $c$ are in $[\tau,2\tau)$.

\paragraph{A common reflection.}
Choose a uniform $z\in R$, put $h=z+w$ and give $z$ the pair
$(I_z,X_z)=(i,x)$. Give each other $z'\in R$ an independent
uniform pair in $\{1,\ldots,P\}\times X$. A destination $z'$
is eligible if $h-z'\in E_{I_{z'},X_{z'}}$, using the sampled
class. To test eligibility, recover the core start as
$\sigma^{-1}(h-z'+X_{z'})$, trace template $I_{z'}$ from it and
check the class and the exclusion of $h-z'$ from the core.
This takes $O(D)$ time per destination. Two eligible choices conflict if they have the same template,
a common vertex on their paths or the same first label.

For the estimate first replace the sampled triple by a uniform
one among the $Ppa'$ triples. For fixed vectors $I$ and $(X_z)$
and shift $h$, let $N_h$ count eligible destinations and $C_h$
conflicting unordered pairs. The resulting joint law is
\[
             \Pr(I,(X_z),h)=(Pp)^{-m}\frac{N_h}{ma'}.
\]
Indeed each eligible destination could have been the initial $z$,
with the other $m-1$ pairs uniform. Thus we can estimate total
conflicts by summing over shifts and averaging over independent
uniform indices and first choices.

Condition on a preparation satisfying the stated bounds on $R$.
These still hold after any earlier trials of the round, which have
preserved $R$ and kept the pool untouched. For each template put
$g_i=p^{-1}\sum_x\mathbf1_{E_{i,x}}$. Then
$0\le g_i\le1$, $\|g_i\|_1\le A_{\max}$ and
$\sum_i\|g_i\|_1=Pa'$. By independence for distinct destinations
and Parseval, equal-template conflicts summed over shifts have
expectation at most
\[
    \frac1{P^2}\sum_i\|\mathbf1_R*g_i\|_2^2
       \le \frac{ma'}P\left(\frac{mA_{\max}}n+O(\lambda^2)\right)
       =\widetilde O(ma'),
\]
since $mA_{\max}/n=\widetilde O(r)$.
For equal first labels, interchange the roles of the templates
and the first labels. The same calculation gives at most
\[
           \frac{ma'}p\big(m+O(\lambda^2)\big)
                                      =\widetilde O(ma'),
\]
using just the bound $n$ on the size of any set of starts
and $m=O(L\lambda)$.

For any two templates $i,i'$, at most $(D+1)^2|A_i|$ ordered
pairs of core paths have a common vertex, by invertibility at
each pair of times. Fix such a pair with core starts $u,u'$.
The expected
number of shifts over independent first labels $x,x'$ that put
the two new starts at different destinations of $R$ is at most
\[
  \mathbb E\,\Delta_R(\sigma(u)-\sigma(u')-x+x')
                =\widetilde O(1/p+m^2/n).
\]
Here $\Delta_R(0)=0$ and we applied \eqref{eq:flow-pair} after
fixing $x'$. The estimate is uniform over the core paths even
when they depend on preparation. Averaging over templates gives
\[
       \widetilde O\big(a(D+1)^2(1/p+m^2/n)\big)=\widetilde O(ma')
\]
since $D\le T$, $m=O(L\lambda)$, $p=\Theta(L)$,
$D^2/p=O(L)$ and $D^2m/n=o(1)$.
For fixed $i,i',x,x'$, at most $(D+1)|A_i|$ ordered pairs
have the new start of the second path on the first core path,
by bijectivity for fixed $x'$. Distinct new starts are
simultaneously eligible at $O(\lambda^2)$ shifts by \eqref{eq:dif},
and different eligible destinations always have distinct new starts.
Including the reverse order, these conflicts contribute at most
$O(a(D+1)\lambda^2)=\widetilde O(ma')$ in expectation.

\paragraph{Gain from compatible paths.}
Under the joint law weighted by $N_h$,
\[
   \mathbb E(C_h/N_h)=\widetilde O(1),\qquad
   \Pr(N_h\ge ma'/(4n))\ge3/4 .
\]
For the latter bound, sum the weights of the smaller classes
over the $n$ shifts. By Markov's inequality and the random-order
greedy argument of Lemma~\ref{lem:pack}, with constant probability
$N_h\ge ma'/(4n)$ and $\widetilde\Omega(N_h)$ compatible choices
survive. Returning to the actual conditional law loses at most
a factor two in this probability.

Write $N'_y$ for the number of positive-time visits to $B_y$
on the selected core paths. The old edges at these visits are
distinct and $\sum_y N'_y=\widetilde\Omega(\tau N_h)
=\widetilde\Omega(r)$. Every active value has excess at least
$r$, so even if many visits use the same value,
\[
   \sum_y \min\{e_y,N'_y\}
       \ge \min\Big\{r,\sum_y N'_y\Big\}
       =\widetilde\Omega(r).
\]
Test the sum on the left before
executing the batch. Require it to be at least $r/\lambda^\gamma$
for a sufficiently large fixed $\gamma$, using the rule for
every sampled class. Here $\gamma$ and the powers of $\lambda$
in this lemma may depend on $C$ in the excess bound.
If the test fails, make no change. When $r/\lambda^\gamma\le 1$,
any nonempty selection passes, since it removes at least one target.

\paragraph{Executing the batch.}
For each retained path write $p_0,\ldots,p_u$ for its successive
vertices including the start $p_0=w$, and $q_i=\sigma(p_i)$
for $1\le i\le u$.
Delete the old edges at all $p_i$ with $i\ge1$ and put
$(p_{i-1},q_i)$ at steps $i\ge2$ with the corresponding
template labels. The selected $z$ are still unused and $p_0=h-z$.
Reverse the disjoint paths of $D_h$ starting at these $p_0$.
A start already free is an isolated vertex. This frees all starts
and can newly occupy only the selected
destinations $z$, so all $q_1$ remain unused. Add $(p_0,q_1)$
with its prescribed label for each choice. These updates are
valid by vertex disjointness and use of distinct templates
and first labels.
They preserve the number of holes. Each counted visit now removes a
distinct edge. All inserted copies are covered by deficits. Thus $e$ decreases by at least
the tested sum, and the round ends.

\paragraph{Costs.}
With a good preparation, each trial conditionally has probability
$\Omega(1/\lambda)$ of some immediate change or successful batch.
Let $e_0$ be the initial excess of the round. In a round stopped
early count the remaining trials as successes as well. The expected
number of successes is $\Omega(K/\lambda)$, so with probability
$\Omega(1/\lambda)$ there are at least $\Omega(K/\lambda)$
successes, using the bound $K$ on their number. If all of these
are of type (A) or (B), the decrease is
$\Omega(K/\lambda)=\widetilde\Omega(e_0/L)$
since $e_0=\widetilde O(Lv)$ and $v\le U$. Otherwise the procedure finishes or the
decrease is at least $e_0/(2L\lambda^\gamma)$, by considering
whether $e$ had fallen below $e_0/2$ before the last change.
Since each new preparation is good with probability $1-o(1)$,
the expected number of rounds is $\widetilde O(L)$ by dyadic
summation.

At preparation build lists of assigned sources per value with
inverse indices, a list of deficits, and a permutation completing
the assignment. Maintain these by updating the affected entries
after each local change. In a local change of type (A) the newly
free source takes the
place of the old one in the completion. For each trial scan the
values initially in excess, at most $L/64$. Use the first $|B_x|$ entries of each active source
list as targets, testing membership by inverse index and sampling
uniformly by cumulative counts. This avoids enumerating $B$.

One trial takes $\widetilde O(L+PD+mD)$ time including the
greedy scan. On the original prefix, before erasing loops, record the
first occurrence of each vertex and prefix sums of target counts.
Testing at each repeat whether the intervening closed segment,
including its ends, contains a target detects every case (B).
Use a stack to split the selected closed segment into simple
cycles or to erase loops in (A) or (C). Clear only entries
touched during the trial. Since $K=O(U)$, $P=\widetilde O(U)$, $D=O(U)$
and $m=\widetilde O(L)$, these costs sum to
$\widetilde O(LU^2+U^3)=\widetilde O(n)$. Adding the single possible
batch execution of cost $O(n)$ gives $\widetilde O(n)$ time and
space per round. This proves the lemma.
\end{proof}

\subsection{Restricting to a proper coset}
\label{sec:proper-coset}

\begin{lemma}\label{lem:proper-coset}
Let $H$ be a known proper subgroup of order $N$ and $1\le L\le n$.
An arbitrary list of $n-L$ values in $a+H$ can be realised
with $O(n)$ work and space outside a family of recursive calls.
These calls solve zero-sum problems whose orders sum to at most
$n$, each of order at most $n/2$.
\end{lemma}

\begin{proof}
Enumerate the cosets by translating a list of $H$ by one
representative of each unmarked coset. For every source coset
$U$ use the destination coset $U+a$. Assign up to $N-1$ labels
per coset, subtract $a$ and pad the resulting list to length
$N$, choosing the last entry to give sum zero. Solve in $H$,
discard the padding and translate the edges back. This gives
the stated recursive calls. Store a table from the $N$ subgroup
indices to parent indices and an inverse table of length $n$.
Build these once and share them across the calls. A subgroup
operation uses one parent operation and a bounded number of
lookups per level of recursion.

Insert the at most $n/N$ remaining labels in the whole group.
As every displacement belongs to $a+H$, each reflection path
is contained in two cosets, so these insertions take $O(n)$ in
total. No sum condition is needed since we leave $L$ vacancies.
\end{proof}

\subsection{Obtaining the reserves for sampled walks}\label{sec:reserve-sharp}

\begin{theorem}\label{thm:moderate}
A zero-sum instance with at least $n/2$ input occurrences of
multiplicity at most $M$ can be solved in expected
$\widetilde O(nL)$ time and $\widetilde O(n)$ space outside
at most one family of recursive calls as in
Lemma~\ref{lem:proper-coset}.
\end{theorem}

\begin{proof}
If at least $n/4$ occurrences have multiplicity at most $L^2$,
use Lemma~\ref{cor:virtual-early} with $F=L^2$ and insert
the last $2L$ labels individually. Otherwise take the least $F$ for which at least $n/4$
occurrences have multiplicity at most $F$. Then $L^2<F\le M$.
Fewer than $n/4$ have multiplicity below $F$, so at least $n/4$
have multiplicity in $[F,M]$. Use $v,d,m_a$ from the
preceding section. If $m_a=2L$ use the same direct solution
with this $F$.

\paragraph{Temporary copies.}
Choose $\lfloor L/64\rfloor$ values of multiplicity in $[F,M]$,
possible since $n/(4M)=\Omega(L^2)$. We can set aside
$\widetilde O(Lv)$ occurrences and add the same or a smaller
number of temporary copies spread as evenly as possible among
the chosen values. Each gets $\widetilde O(v)$ extra copies,
which can be corrected by Lemma~\ref{lem:template-correct}.
In particular, suppose all but $\widetilde O(Lv)$ occurrences
lie in one known coset of a proper subgroup. All chosen values
must be in the coset since $F=L^2v$. Set aside the exceptions,
increasing their number to at least $L$ as needed, and add enough
copies in the coset to obtain $n-L$ labels. Realise them by
Lemma~\ref{lem:proper-coset} and correct the excess. This
procedure is used only when detected in advance of the walk trials.

\paragraph{Preparing generators.}
For support size at least $M$, skip this step and the next.
Otherwise use $A=\lceil v\rceil\lambda^{50}$ and
$J_0=L\Lambda^2$. Prepare $J_0$ sets $D_0$ as in
Lemma~\ref{lem:virtual-cont}(i), one at a time, reserving $A$
copies per member in each set. At any preparation step take
$C$ to consist of all values with at least $A$ copies still
available. All reservations together have size
\[
 O(J_0A\lambda)=\widetilde O(Lv)=o(L^2)
\]
where the last estimate uses $v\le U=O(L/\Lambda^{50})$ and
the explicit first bound. At most $MA=o(n)$ further available
occurrences are outside $C$. Thus from the $n/4$ occurrences
of multiplicity at most $F$ there remain $\Omega(d)$ different
values in $C$. Choose $a\in C$ and find the short generating
list from Section~\ref{sec:flow}. It gives a set $D_0\subseteq C$
containing $a$ with $C-a\subseteq\lambda V$. If the subgroup
generated has order at least $M$, reserve the copies as planned.
The whole preparation takes $\widetilde O(nL)$ time and
$\widetilde O(n)$ space.

If at any step the subgroup $K$ generated has order less than
$M$, abandon all these reservations. We have found a coset
$a+K$ containing all but $O(J_0A\lambda+MA)=O(MA)$ original
occurrences and containing the $\Omega(d)$ values just found.
It contains all chosen values for temporary copies, since
each started with at least $F$ copies, and $J_0A\lambda=o(F)$,
$A=o(F)$. In this case prepare the next type of reserve.

\paragraph{Lists with distinct partial sums.}
For each dyadic range $b<m\le 2b$ meeting $2L<m\le m_a$,
prepare $4b$ lists of length $k_b=\lceil 4F/(Lb)\rceil$ as in
Lemma~\ref{lem:virtual-cont}(ii), using disjoint occurrences.
We have $k_b\ge R_0$ in this range, and $k_b=O(v)$.
The total number of entries is $O(Lv\lambda)$.
Enumerate the cosets of $K$ by translating a list of its
elements by one representative of each unmarked coset.
Record available occurrences by the residue $g-a+K$.

To construct a list of length $k=k_b$, if there are at least
$2k$ different available nonzero residues, build it greedily.
After $i<k$ steps at most $i$ residues have disappeared and
at most $i$ nonzero choices would repeat a partial sum.
Keep a list of nonempty residues, deleting by swapping with the
last entry. Scanning at most $2k$ entries at each step and
marking visited coset indices takes $O(k^2)$ time per list.
With fewer than $2k$ nonzero residues at the outset, use only those with at least
$k$ remaining occurrences, ignoring fewer than $2k^2$ occurrences
outside the coset. If the retained residues generate a group of
order greater than $k$, take $k$ steps of a directed path through
distinct vertices starting at zero. Here we use the elementary
abelian-group construction of Holszty{\'n}ski and Nathanson,
Theorem~3.1 in Holszty{\'n}ski and Strube~\cite{HolsztynskiStrube1978}.
See also Morris~\cite[Proposition~19]{Morris2013}. Starting with
a path covering the trivial subgroup, adjoin generators one by
one. To extend to the subgroup obtained by adding a generator,
follow the old path, take a step by that generator, follow a
translate of the old path, and continue through all successive
cosets. Stop at length $k$. With lists of nonempty residues,
direct scans and enumerations stopped at size $k+1$, this takes
$O(k^3)$ time per list, $\widetilde O(n)$ in total since
$\sum_b b k_b^3=O(Lv^3\lambda)$.

If the retained residues instead generate a subgroup of order
at most $k$, its inverse image $K'$ has order below
$kM=O(vM)=o(n)$. All but $O(Lv\lambda+k^2)=\widetilde O(Lv)$
original occurrences are in $a+K'$, even counting those in the
lists already prepared as exceptions. Apply the coset procedure
above and stop.

\paragraph{Sampling $X$ and starting the construction.}
Put $p=\lceil Lv\rceil\lambda^5=o(L^2)$. When the support has
size at least $M$, take $X$ to be a uniform sample of $p$
distinct support values. Otherwise choose $p$ distinct values
for $Z$, then sample $X$ uniformly without replacement from
the remaining distinct available values, again with size $p$.
In the partial-sum case restrict $X$ to $a+K$. There are always
$\Omega(d)$ values for this sample, since $d=\Omega(L^2)$
and the earlier reservations touched $o(L^2)$ distinct values.
Set aside one occurrence per sampled value.

With probability $1-o(1)$ every subset of $X$ of size at least
$9p/10$ satisfies \eqref{eq:walk-spectrum}, with parameter
$M$ in the large-support case and $d$ otherwise. This follows
by exactly the sampling argument of Lemma~\ref{lem:partial-walk},
since each sample is of size $o(1)$ times its population.
We handle the possibility of a bad sample by a time limit on
the number of trials, as detailed below.

Replace all reserved occurrences by temporary copies, obtaining
a modified list of length $n$. At least $\Omega(n)$ occurrences
of multiplicity at most $F$ remain, since copies were added at
$O(L)$ values, initially accounting for at most $O(LM)=o(n)$
occurrences, and only $\widetilde O(Lv)$ indices were reserved.
Use Lemma~\ref{cor:virtual-early} to reach $m_a$ holes.
During the walk phase use only reserves as new labels. At
correction recompute deficits from the original multiplicities.
Every assigned multiplicity stays bounded by the original count
plus its extra copies. In the partial-sum case there are at most
$r=O(MA)$ assigned labels outside $a+K$ throughout. Indeed
even using all reserved occurrences adds at most
$\widetilde O(Lv)=o(MA)$ such labels, and temporary copies
are all in the coset. Thus
\[
            r(j+R_0)/n=O(v^2\lambda^{51}/L^2)=o(1).
\]

\paragraph{Finishing the construction.}
While $m>2L$ use Lemma~\ref{lem:virtual-short} in the large-support
case, limiting the chosen walks to $\lceil m/L\rceil$. In the
other two cases use Lemma~\ref{lem:virtual-cont}. Truncate lists
to the required length $R_0$. Accept only batches with gain
at least $m/(L\Lambda)$. For $W$ chosen walks, test
$\lceil W/2\rceil\ge m/(L\Lambda)$ before executing the batch.
An unsuccessful trial may rearrange vacancies in preparation
but uses no reserved occurrence. When a batch is accepted, discard the used indices of $X,Z$,
the generator set with its reserved copies, or the lists used,
as applicable.

In total at most $2m_a$ walks are selected. Thus at most
$2jm_a=o(p)$ indices are ever used from either pool. In the
partial-sum case, while $m$ holes remain in a range $(b,2b]$,
at most $2(2b-m)$ lists in this range have been used, leaving
at least $m$ intact. The bound $mp=O(n)$ follows from
$m\le m_a=O(Lv)$ and $p=o(L^2)$. There are at most
$O(L\Lambda\lambda)<J_0$ accepted batches. Above $L\Lambda$
holes this follows by harmonic summation, and at most
$L\Lambda$ further batches are needed since each gains at
least one placement. Since
$\lceil m/L\rceil\le m-L$ throughout, we stop with $L\le m\le 2L$.
Correct the excess by Lemma~\ref{lem:template-correct}.

For a good initial sample, the probability of acceptance is
bounded below by an absolute positive constant, conditionally
at every trial. Here we choose $\beta$ sufficiently large. The
powers of $\lambda$ lost in the walk lemmas are fixed independently
of $\beta$. The bounds there use $R_0=O(U)$ and $U/L=O(\Lambda^{-50})$
only as upper bounds. Once $\beta$ is fixed, the reservation
budget $O(J_0A\lambda)$ permits $C=2\beta+54$ in
Lemma~\ref{lem:template-correct}. Choose the progress
threshold exponent of that lemma last.
The expected number of trials is
$O(L\Lambda\lambda)$. Restart from the sampling of $X$ if $J_0$
trials were used without finishing. Discard the partial
assignment, restore all precomputed reserves and draw the
sample and all subsequent randomness afresh.
By Markov's inequality and
the probability of a good sample, an attempt reaches the correction
stage with probability bounded below. Even a failed attempt takes
expected $\widetilde O(nL)$ time and $\widetilde O(n)$ space
and involves no recursive calls. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharper}]
Theorem~\ref{thm:limited-high} gives the bound with $L=J$ and
Theorem~\ref{thm:dense-support} gives the term $n^2/S$.
For the remaining bound choose $L$ as at the start of this section
and apply Theorem~\ref{thm:limited-high} or
Theorem~\ref{thm:moderate} according to the multiplicities.
For orders below a fixed threshold use individual insertions.
At depth $i$ the orders $n_j$ satisfy $n_j\le n/2^i$ and
$\sum_j n_j\le n$. An operation takes $O(1+i)$ time by the
shared tables in Lemma~\ref{lem:proper-coset}. Thus the expected
time outside child calls at this depth is at most
\[
 O\left((1+i)\lambda^c\sum_j n_j^{6/5}\right)
   =O\left((1+i)2^{-i/5}\lambda^c n^{6/5}\right)
\]
for a fixed $c$, including bounded orders by increasing the constant.
The series in $i$ converges. Depth-first execution reuses storage
across siblings and the orders on each active chain sum to at most
$2n$, giving $\widetilde O(n)$ space. All three bounds
have the same space guarantee. Choose the algorithm by comparing
$n^{1/5}$, $J$ and $n/S$.
\end{proof}

\section{Witness counts and the cost of a single repair}\label{sec:limitations}

The disjointness argument also gives information about the number of
outputs of the simple random rule and the cost of completing a
prescribed partial assignment. The latter is a different question from
constructing a witness when one can choose the intermediate states.

\begin{proposition}\label{prop:count}
For $n\ge2$ every zero-sum list has at least
\[
                        \frac{n!\,(n-1)!}{(n-1)^{n-1}}
\]
ordered witnesses. No single output of Theorem~\ref{thm:random}
has probability higher than the reciprocal of this number.
\end{proposition}
\begin{proof}
There are $n!(n-1)!$ equally likely histories of ordered hole pairs.
Given the output, remove the forced last slot. At each backward step
the most recently inserted pair $(t,q)$ is known from its index.
For any proposed parameter $h$, the other hole had to be $s=h-q$.
The value $h=t+q$ is excluded by $s\ne t$. For each of the other
$n-1$ possibilities there is at most one predecessor. Indeed, delete
the arc $t\to s$ in $D_h$ and reverse the path now starting at $s$.
Iterating for $n-1$ steps gives the bound.
\end{proof}

The mean witness count over all $n^{n-1}$ zero-sum lists is
$(n!)^2/n^{n-1}$. Dividing this mean by the bound in
Proposition~\ref{prop:count} gives $n(1-1/n)^{n-1}\sim n/e$.
If a zero-sum list consists of distinct differences, the
corresponding count is that of additive triples with one
permutation fixed. In this case Eberhard
\cite[Theorem~1.2 and p.~2]{Eberhard2017} gives the stronger asymptotic
$(e^{-1/2}+o(1))(n!)^2/n^{n-1}$.

The bound also applies to the permanent of the Cayley table.
Let $f_v$ be the multiplicity of $v$ and form the matrix
$A=(Z_{u+v})_{u,v\in G}$ in commuting variables $Z_g$.
Hall's criterion determines which monomials occur in
$\operatorname{per} A$~\cite[Theorem~5.3]{Panyushev2011}.
For a zero-sum list, the coefficient of $\prod_v Z_v^{f_v}$ is at least
\[
             \frac{n!\,(n-1)!}{(n-1)^{n-1}\prod_v f_v!}
             \qquad(n\ge2).
\]
Indeed each permutation contributing to the coefficient specifies
an unordered set of pairs with the required sums. There are exactly
$\prod_v f_v!$ ways to assign those pairs to the input occurrences.

\subsection{Optimal repair with two holes}
An old label moves if its ordered source and destination pair changes.
Even if every form of repair is allowed, inserting one more label
into an arbitrary partial realisation may require linearly many moves.

\begin{theorem}\label{thm:linear-recourse}
For every $n\ge4$ the maximum, over compatible two-hole partial
states in $\mathbb Z/n\mathbb Z$, of the minimum number of old
labels that must move to complete the state is exactly
$\lfloor(n-2)/2\rfloor$. This value is already forced by the
first insertion, whichever remaining label is placed first.
\end{theorem}

\begin{proof}
For the upper bound fix either remaining label. The two orientations
use the same reflection parameter. The two paths are disjoint, so
reversing a shorter one moves at most $\lfloor(n-2)/2\rfloor$
old labels. The last slot is forced.

For the converse put $q=\lfloor n/2\rfloor$ and $k=\lfloor q/2\rfloor$.
Use ordinary integer representatives. Put displacement $1$ at
the sources
\[
                  A=[0,k)\cup[q,q+k),
\]
leave holes at $k$ and $q+k$, and put displacement $0$ at the
remaining sources. The unused destinations are $0$ and $q$.
Prescribe the two missing displacements as $q-2k$ and $n-q$.
The completed list has $q$ unit displacements, one jump of
length $n-q$, and otherwise zeros.

In any completed permutation of positions, the displacement sum
on each nontrivial cycle is a positive multiple of $n$. As the
total is $n$, there is just one such cycle. Its unit displacements
therefore occupy a circular interval $I$ of $q$ consecutive sources.
This interval meets $A$ in at most $k$ points. Indeed, if it meets
both blocks, it contains a gap of length at least $q-k$ between
them. Moreover $I$ contains at most one of the two holes because
their circular distance is $q$.

Thus at least $k$ old unit labels must move. The interval $I$ also
contains at least $q-k-1$ old zero labels, which must move too.
The total is at least $q-1=\lfloor(n-2)/2\rfloor$. After inserting
either new label, the last slot is forced without further changes,
so the same lower bound applies to the first insertion.
\end{proof}

\subsection{An explicit input for the uniform ordered-pair rule}

The example with a distinguished hole in Section~\ref{sec:random}
concerns a deterministic choice of the ordered pair. The following
lower bound starts from the empty assignment and applies to the
random choice in Theorem~\ref{thm:random} itself.

\begin{proposition}\label{prop:ordered-binary-short}
In $\mathbb Z/n\mathbb Z$, if the first $n-1$ differences are zeros
and ones, uniform ordered hole pairs traverse $O(n\log n)$ old arcs
in expectation. The alternating prefix $0,1,0,1,\ldots$ attains
$\Omega(n\log n)$. The last difference balances the sum.
\end{proposition}

\begin{proof}
At $m$ holes, partition the circle into gaps from each unused
destination, included, to the next, excluded. Each gap consists of
$a$ unit sources, one hole, and $b$ zero sources, in this order.
Indeed its first source cannot be a zero, a unit cannot be followed
by a zero, and after a hole or zero all further sources in that gap
must be zeros to cover their destinations. The final source cannot
be a unit. The gap length is $w=a+b+1$.

For next label zero and holes $s,t$, walk backwards from $s$ in
$D_{s+t}$. The old sources visited alternate between the units
$t-1,t-2,\ldots$ and the zeros $s+1,s+2,\ldots$. Thus the traversal
length is $\min(2a_t,2b_s+1)$, with subscripts denoting gaps.
For label one it is $\min(2b_t,2a_s+1)$ by symmetry. Averaging the
first argument of each minimum gives at most $2n/m$, proving the
upper bound.

For label zero the holes of $t$ and $s$ move alternately left and
right until a placement succeeds. A left move changes a unit to a
zero and a right move changes a zero to a unit. The records before
insertion and immediately after placement, before merging, are
\[
\begin{array}{c|cc}
 & \text{gap of }s & \text{gap of }t\\ \hline
 \text{before} & (a_s,b_s) & (a_t,b_t)\\
 \text{after if }a_t\le b_s & (a_s+a_t,b_s-a_t) & w_t\text{ zeros}\\
 \text{after if }a_t>b_s & w_s\text{ units} & (a_t-b_s-1,b_t+b_s+1)
\end{array}
\]
A filled gap merges into its predecessor if all zero, into its
successor if all unit. For label one reverse directions and types.
Thus the two records determine the disappearing gap and merge side
before the neighbour is inspected. The other gap retains its length
up to the merge, even when it is that neighbour.

Give the initial gaps temporary names in uniform cyclic order.
Choose the two surviving names uniformly and reveal the required
neighbour only at a merge. Keep the neighbour's name. The surviving
order stays uniform conditional on these choices and revelations,
since the deleted name can be reinserted uniquely on the specified
side of the revealed name. Hence a disappearing gap of length $w$
merges with a neighbour of mean length $(n-w)/(m-1)$. Also
$\mathbb E w\le2n/m$, since one of the selected gaps disappears.
The sum $P_m$ of squared gap lengths increases by twice the product
at each merge, so
\[
  \mathbb E(P_{m-1}-P_m)\le 4n^2/(m(m-1)),
  \qquad \mathbb E P_m\le4n^2/m.
\]

For the alternating input and $1024\le m\le n/4$, with probability
at least $1/2$ we have $P_m\le8n^2/m$. Discard for analysis gaps
of length above $64n/m$, totaling at most $n/8$ positions.
On the remaining gaps each of $\sum a_i,\sum b_i$ is at least
$n/5$, while $\sum a_i b_i\le P_m/4$. Thus
$\sum_{i\ne j}a_i b_j=\Omega(n^2)$. For label zero the traversal
with $t=i,s=j$ has length at least $2a_i b_j/(64n/m)$. Interchange
$s,t$ for label one. Averaging gives $\Omega(n/m)$ expected
traversals. Summing proves the claim.
\end{proof}

\section{Formalisation and implementation checks}\label{sec:lean}

The Lean sources are in the ancillary directory \texttt{anc/lean},
and the standalone Python checks are in \texttt{anc/code}. The C++
programs, their tests and the guides to the Lean library are at
\url{https://github.com/Matistjati/permutation-differences}.
To limit the number of files, most of the library is stored in
\texttt{anc/lean/bundles}. Running \texttt{restore.py} in \texttt{anc/lean}
recreates the individual files before a build.
The Lean~4 project~\cite{Lean2021} pins Lean and
Mathlib~\cite{Mathlib2020} at version \texttt{v4.35.0-rc3}.
The file \texttt{lake-manifest.json} lists the exact dependency
commits. The inputs to the formalisation have the form $x:I\to G$
with $I$ and $G$ finite of the same cardinality. A permutation in
the statement is a bijection from $I$ onto $G$. The declaration
names below are relative to the namespace \texttt{ModularGame}.

There is earlier Lean work on the underlying insertion.
The repository of Gonz\'alez-Caro~\cite{Alegonca2026}
formalises the rearrangement theorem of Di and Peng. By induction
in an additive commutative group, its reflection module proves
the reflection operation, its dual and the existence of a
realisation with one spare eligible position. The present
formalisation was developed independently and tracks the changes
of matching and their costs.

\paragraph{Decision, witnesses and lower bounds.}
Theorem \texttt{hall} proves the criterion for ordered sums.
For the Chair Game, \texttt{Chairs.cyclic} and
\texttt{Chairs.multiplicity} give the criterion and verify the
counts when occurrence $i$ moves from $-b_i$ to $a_i$.
Theorems \texttt{Decision.Tree.optimal} and
\texttt{Decision.expected\_reads} give an $n$-query test and a
lower bound of $(1-2\varepsilon)n$ expected distinct queries on
the zero list when $n>1$ and the error on each input is at most
$\varepsilon$. The proof uses a single input-independent distribution of
answer functions and query sets. Agreement on the positions
queried must preserve the answer. Theorem
\texttt{Decision.finite\_tape} applies this bound to arbitrary
finite distributions on adaptive query trees.
The theorem \texttt{witness\_count} gives the bound in
Proposition~\ref{prop:count} with the denominator cleared.
The library also proves the corresponding probability bound, the
mean count and the permanent coefficient identity.
The modules in \texttt{Lower} cover the two-hole obstruction,
the binary examples and the bounds with prescribed state sizes.
They count moved labels, path lengths and predecessor lookups.

\paragraph{Deterministic constructions.}
Theorems \texttt{elementary\_abelian} and \texttt{fast\_abelian}
give construction traces ending in witnesses. For the latter the
total charge is at most
\[
  30\,000\,000\,000\, n L\,(1+\lfloor\log_2 n\rfloor)^2,
        \qquad L=\lfloor n^{1/3}\rfloor .
\]
Charges account for the sizes of tables and scans, the number
of queries and the lengths of reversed paths. The trace includes
the choice of a reserve, the two ways of processing its complement,
and completion with sparse batches. For the elementary algorithm,
\texttt{Ranked.elementary} reuses a single subgroup chain. The
table indexes ordered pairs by the rank of their negated sum.
Theorem \texttt{Ranked.Passes.generated\_budget} covers generating
and reading the prefix queries, scanning for partners and updating
the table. For the faster algorithm,
\texttt{Convolution.exact\_convolution} proves exact
recovery from the dyadic computation and bounds the sizes of
the packed operands. It uses an entrywise error estimate in
place of the operator norm estimate in Appendix~\ref{sec:convolution}.

At each merge of $d$ real colours, \texttt{Blend.Build.bounded}
records the pivots used for dyadic rounding. A pivot can occur at
time zero. Theorem \texttt{Tableau.pivot\_quot} checks exact division.
In \texttt{Blend.Pivot}, the lemmas \texttt{State.cap\_ratio} and
\texttt{State.gap\_ratio} give fractions for the candidate times.
Theorem \texttt{Code.cross} justifies comparing nonnegative
fractions by cross multiplication. Theorems \texttt{State.codes}
and \texttt{Code.update} handle the selected step and bound
intermediate products. After $k=1+\lfloor\log_2 n\rfloor$ levels
the final weights have numerators and a common denominator of
absolute value at most $2^{(2d+1)(k+1)^2}$. The formal proof uses
the actual displacement of a repaired edge and bounds total shortage
on the required colours. Lemma~\ref{lem:blend} marks these edges as dummy.

\paragraph{Randomised constructions.}
Theorem \texttt{Matching.trace\_exists} and the lemmas on
\texttt{Matching.Trace} identify the list traversed at insertion,
its length and the resulting holes. For a uniform ordered pair,
\texttt{Matching.Plan.expected\_two} and \texttt{Matching.Average.tail}
bound the expected number of old arcs traversed by $2n\sqrt n$
and the probability of exceeding $5n\sqrt n$ by $\exp(-\sqrt n)$.
The trees even allow the next index to depend on earlier choices.
For a fixed order, \texttt{FixedOrder.joint\_mean} bounds the
expected sum of draws and traversals up to any cutoff in raw
draws by $4n+2n\sqrt n$. Theorem \texttt{FixedOrder.joint\_tail}
bounds the probability of exceeding $8n$ draws or $5n\sqrt n$
traversals by $2^{-n}+\exp(-\sqrt n)$.

For Lemma~\ref{lem:mixholes}, \texttt{MixingJoint.distribution}
gives one experiment that preserves the realised indices, produces
the ordered tuple of $16m\lambda$ independent uniform samples
and satisfies all the applicable conclusions simultaneously with
probability at least $1-n^{-6}$. Here $\lambda=\lceil\log_2(2n)\rceil$.
The mean number of steps plus old arcs traversed is at most $32n\lambda$.

The theorems \texttt{fifth\_abelian} and \texttt{adaptive\_abelian}
give finite charge bounds for the uniform and input-dependent
constructions of Theorem~\ref{thm:sharper}. With
$w=\max(1024,1+\lfloor\log_2 n\rfloor)$ they give, respectively,
\[
   2 n^{6/5}w^{5201}
     \qquad\text{and}\qquad
   2n\min\{n^{1/5},J,n/S\}w^{5201}.
\]
These deliberately generous bounds hold for every admitted
process (\texttt{fifth\_all} and \texttt{adaptive\_all}).
The scalar results give a legal execution, a lower bound tending
to one for the probability of success and a convergent upper
bound on the expected charge. The inner trade samplers use
their conditional laws on acceptance and their mean charges
including failed draws.

Theorems \texttt{fifth\_law} and \texttt{adaptive\_law} construct
distributions on the returned pairs. Separate recursive calls
use independent randomness. The continuation acts on the entire
tuple of answers, with a uniform bound on its cost. Theorems
\texttt{Outputs.every\_fifth} and \texttt{Outputs.every\_adaptive}
verify the conclusions for every admitted choice of these laws.

Theorems \texttt{Cutoff.fifth} and \texttt{Cutoff.adaptive}
provide a version of each process with a common cutoff $t$
on every retry loop, including each acquisition of a trade,
at every depth. The frequent-value branch already has this form.
An interrupted attempt may lead to another attempt.
A run without an output contributes zero to every test of the
output. As $t$ increases the total mass tends to one. The two
processes have the same limits for the expected charge and
for every real-valued test. Theorems \texttt{Cutoff.uniform\_support}
and \texttt{Cutoff.adaptive\_support} identify the support of the
limiting law with the union of the finite capped supports.
Every pair in this union has a legal execution for the corresponding
report and satisfies all the equations.

Theorem \texttt{InputScan.correct} verifies the computation of $J$
and $S$ by a histogram, a bucket sort and a threshold scan in at
most $64n$ charged operations. For every admitted choice,
\texttt{Cutoff.printed} charges this scan and one output record per
occurrence even on timeout. This raises the coefficient in the
second bound from two to three. Theorems \texttt{Cutoff.ordered}
and \texttt{Cutoff.chairgame} exhibit such processes for zero-sum lists.

The proof uses $T=\lceil n^{1/5}\rceil$, $\Lambda=w^{200}$
and $L=T\Lambda^{10}$. For $T<\Lambda^{100}$ the fourth-root
algorithm works with parameter $T\Lambda^{25}$, since
$(T\Lambda^{25})^4\ge n$. In the large range the finite estimates
use modified rounding and constants. In particular the parameter
for spreading is $\lfloor n/(128F)\rfloor$, the lists have length
$\lceil512F/(Lb)\rceil$, and the sample size is $m_aw^5$.
A population of $M$ or $\lfloor n/(128F)\rfloor$ distinct
eligible values suffices. The formal algorithm restores the
previous matching on rejection.

The three walk procedures in \texttt{Operational} have acceptance
probability at least $1/64$ for a good sample under their respective
hypotheses. In the flow case the same cut estimate leaves
$7N/8-N/8=3N/4$ before rounding. The formal proof uses
$F_0=\lfloor 3N/4\rfloor$ to reach $\lceil N/2\rceil$ integral
paths and filters at $4C$ visits. The formal charges include
preparation, the packets, continuations and two reflections.
The construction in \texttt{Reserve} supplies the hypotheses, caps
the number of trials, and accounts for the dependence of later
success on the earlier matching. In the sampled branch a fresh
attempt succeeds with probability at least $1/4$. The correction uses
\texttt{Template.correct} and \texttt{Template.Correction.work}.
It scans all records on the sampled axis in a fixed order,
using \texttt{Template.inspection\_charge} for the cost. It uses
a binary decomposition for interrupted paths and runs a bounded
number of rounds before restarting the correction.

For recursion \texttt{Reserve.Family.respond} works
for every tuple of correct answers from the smaller groups.
The charge adds the child charges and a uniform bound for the
remaining work. A union bound controls noncompletion. With $w$ and
$\Lambda$ fixed throughout, \texttt{WeightedDepth.root} bounds the
budget at depth $i$ by $2n^{6/5}\Lambda^{26}(7/8)^i$. Its sum
over $0\le i<w$ with weight $i+1$ is at most $128n^{6/5}\Lambda^{26}$.

The proof of Theorem~\ref{thm:limited-high} in
\texttt{Hierarchy.frequent\_abelian} uses a variant of the merge
in Section~\ref{sec:cut-correction}. At each node it closes
the two child paths together with a formal arc from the end
to the start. In the split into two partial permutations it
passes the side containing this arc upwards, removing the arc
but allowing disjoint cycles to travel with the path. The
other side supplies the update after steps entering holes are
dropped. At the root the update may delete one extra edge.
The C++ implementation follows the stack version in the text.

\paragraph{Scope.}
In both the early and the later walk phases, the acceptance
test uses the actual gain. The probability analysis counts
a subset of the successes at each valid state. For instance,
the flow procedure can keep a batch even when its cut estimate
fails. The trial need never test that estimate.

In the early and dense-support phases, the marking pass in
\texttt{Operational.Marked} gives the same greedy choice and uses
at most $10mQ(j+1)$ marking accesses for walks of length at most
$j$. Including these accesses costs at most eleven times the
local charge \texttt{Support.work}. In the long phase,
\texttt{Operational.local\_scan} uses at most $m^2$ pairwise tests.
Theorem \texttt{Operational.flow\_and\_scan} budgets the blocking
flow together with an allowance of $64L$ per test.

The formal results concern the mathematical operations and
allowances specified by the traces. Their interpretation as
time and space bounds relies on the implementation arguments
in this paper. Examples include subgroup representations,
table access, enumerating packets, restoring a saved matching,
generating random words and performing fast integer arithmetic.
The file \texttt{lean-guides/COVERAGE.md} in the repository maps each
numbered statement to the corresponding proofs. The files \texttt{Axioms.lean} and
\texttt{Audit.lean} report the axiom dependencies of the principal
declarations and check the whole imported library, respectively.
The latter also checks the names in \texttt{COVERAGE.md}, which
should first be copied into \texttt{anc/lean}.

\paragraph{Implementation.}
The C++ programs for cyclic groups implement the deterministic
algorithms, the simple random rule with or without the shorter-path
variant in Corollary~\ref{cor:short}, and the construction of
Theorem~\ref{thm:limited-high}. For each of the $873\,612$
ordered lists through $n=7$ we compared feasibility with exhaustive
permutation enumeration. For the $1\,827\,917$ multisets of sizes
$8$ through $12$ we used the zero-sum criterion. For each successful
construction we checked both permutations and every input equation.
These small tests do not reach the energy selection and extraction
in Section~\ref{sec:sparse}. We also ran the fast solver on $850$
structured and random cases through $n=10\,007$, including
instances with few distinct values, mostly distinct values and
mixtures of the two. The full run of \texttt{verify\_fast} executed
$2\,724$ sparse rounds, $2\,728$ sparse batches and $50\,682$
path reversals to change the holes. For the algorithm of
Section~\ref{sec:cut-correction}, we also tested $11\,064$
structured and random cases through $n=100\,000$. For feasible
cases of size at most $256$ we checked the completion, the
assigned counts and the deficit list after each update.
The repository includes the tests.

A separate check of Lemma~\ref{lem:two-reflections} enumerated
$47\,066$ admissible single-walk cases in cyclic groups through
order five, normalising the first reflection to zero and varying
the second. We also tested $36\,000$ random batches in cyclic and
binary groups. In each we checked the changed displacements,
both injectivity conditions and the lower bound on the number
of placements. The full construction of Section~\ref{sec:extension} lies
outside these tests.

\section{Open questions}
Can one obtain near-linear expected time on every input, or match the
randomised bound deterministically? Can one avoid scanning most of the group
to find and execute a batch when few holes remain? Is there a comparable
bound for algorithms that must process the indices in a prescribed order
but may revise earlier assignments?

\appendix
\section{Group order and exact convolution}\label{sec:groups}

We give details of the primitives used above so that the time bounds
also hold with an indexed group and no supplied cyclic decomposition.
For context, Chen and Fu~\cite{ChenFu2011} give a deterministic linear-time
basis algorithm when the group elements are listed. We need only the
following elementary chain construction.

\subsection{An order from cyclic quotients}\label{sec:cells}

Build $G_0=\{0\}<G_1<\cdots<G_a=G$ and let $N_i=|G_i|$.
Choose any $g_i$ outside $G_{i-1}$, let $d_i$ be the least positive
integer with $d_i g_i\in G_{i-1}$, and enumerate $G_i$ as the concatenation
\[
      G_{i-1},\quad g_i+G_{i-1},\quad\ldots,\quad(d_i-1)g_i+G_{i-1}.
\]
Test successive multiples until they return to the old subgroup.
The displayed cosets are distinct and $N_i=d_iN_{i-1}$. A table of
ranks permits constant-time membership tests in each prefix subgroup.
A pointer scanning the element indices for the next missing element never
needs to move backwards. The work and storage are $O(n)$ since the sizes
at least double. The rank of $\sum_i z_i g_i$, with $0\le z_i<d_i$, is
$\sum_i z_i N_{i-1}$. This is a unique representation even when the
quotient extensions do not split.

A cell at level $i$ has the form
\[
                v+\{0,g_i,\ldots,(k-1)g_i\}+G_{i-1},
                  \qquad 1\le k\le d_i .
\]
It consists of $k$ consecutive cosets of $G_{i-1}$ in one coset of $G_i$,
allowing wraparound. It is the union of at most two rank intervals.
The translate or negative of a cell is another such cell, and the sum of
a constant number of cells at the same level is one cell with width at
most the sum of their widths. To find the intervals, use the rank of the
starting element to read the upper digits and the starting digit at $i$.
The lower digits are unrestricted. A rank interval can be partitioned
into $O(\log(2n))$ cells by taking the consecutive whole cosets at each
level and descending at its two boundaries. At any level at most two
cosets are partial. This gives property (iii) of Section~\ref{sec:dense}.

For $1\le u<n$ choose $i$ with $n/N_i\le u<n/N_{i-1}$. In each of the
$e=n/N_i$ cosets of $G_i$, partition the $d_i$ digits into $\lfloor u/e\rfloor$
consecutive intervals of sizes differing by at most one. These give at most
$u$ nonwrapping cells of size at most $4n/u$. For $u=n$ use singletons.
The sum rule gives property (i). The partition and a cell containing any
specified triple sum of cells can be found from the digits in the stated time.

\subsection{Convolution on a cell}

For a cell of width $k$ and start $v$, represent its elements by
$(z,j)$ via $v+jg_i+z$, with $z\in G_{i-1}$ and $0\le j<k$.
Convolve the two arrays, extended by zeros, on
$G_{i-1}\times\mathbb Z/(2k)\mathbb Z$. The last coordinate of any
contributing sum lies between $0$ and $2k-2$, so no reduction occurs in
that coordinate. Add the entry for $(z,j)$ to the count for the actual
group element $2v+jg_i+z$. This last addition handles possible collisions
between representations when $2k>d_i$. The auxiliary group has size twice
that of the cell and inherits a subgroup chain by appending one cyclic
factor. Sorting the resulting list by index and using binary search
gives property (ii) once we establish the full convolution bound.

\subsection{Exact integer convolution}\label{sec:convolution}

\begin{lemma}\label{lem:convolution}
On a group of order $N\le 2n$ with the chain above, two arrays of
integers of absolute value $n^{O(1)}$ can be convolved exactly in
deterministic $\widetilde O(N)$ time and space.
\end{lemma}

\begin{proof}
For a cyclic group, ordinary polynomial multiplication followed by
folding the coefficients suffices. For nonnegative coefficients we can
pack each polynomial into an integer by evaluation at a power of two
larger than any product coefficient. The product then contains the
answer without carries between digits. Separate positive and negative
parts for signed inputs. The same argument handles coefficients with
$\log^{O(1)}(2n)$ bits, by fast integer multiplication
\cite[Chapter~1]{BrentZimmermann2010}.

For completeness we detail the reduction for a general chain, using
the finite abelian Fourier transform \cite{Oberst2007}. Use the convention
$\widehat f(\chi)=\sum_x f(x)\chi(x)$ for a complex character $\chi$.
At one extension write $K=G_{i-1}$, $g=g_i$, $d=d_i$. Each character
$\chi$ of $K$ has $d$ extensions, determined by
\[
             \chi'(g)=\lambda\omega_d^t,\quad
             \lambda^d=\chi(dg),\quad 0\le t<d,\quad
             \omega_d=\exp(2\pi\mathrm i/d).
\]
Indeed $dg\in K$ gives the only relation to check when adding the
generator. This recursion enumerates $N$ distinct characters. They are
orthogonal, since translating the sum of a nontrivial character by an
element on which it is nontrivial multiplies the sum by a factor
different from one. The inverse is the conjugate transpose divided
by $N$, and convolution becomes pointwise multiplication.

Compute the $d$ transforms on $K$ of $z\mapsto f(jg+z)$. For each
character of $K$, multiply the $j$th result by $\lambda^j$ and perform
a length-$d$ cyclic transform over $j$. For the inverse, undo the
operations in reverse order. To specify all required roots, store
character values on the previous generators as exponents modulo $|K|$.
The digits of $dg$ then give the exponent of $\chi(dg)$ by a dot product.
An exponent $e$ modulo $|K|$ gives the choice
$\lambda=\exp(2\pi\mathrm i e/(d|K|))$. This preparatory work takes
$\widetilde O(N)$ time over the chain. For the length-$d$ transform
use Bluestein's identity \cite{Bluestein1970}
\[
      \omega_d^{jt}=\omega_{2d}^{j^2}\omega_{2d}^{t^2}
                              \omega_{2d}^{-(j-t)^2}.
\]
It reduces the transform to diagonal scalings and one ordinary linear
convolution of length $O(d)$. Thus each level requires operations
on arrays of total length $O(N)$. For the inverse, the same
reduction uses conjugate roots and the inverse order of the scalings.

Here are precision details to ensure a deterministic bit bound. Approximate
each root by complex dyadics to error at most $2^{-B}$,
$B=C\lceil\log_2(2n)\rceil^2$, with a sufficiently large constant $C$.
These numbers can be computed in $\log^{O(1)}(2n)$ bit operations each,
for example by reducing angles modulo $2\pi$ and using Taylor series on
a bounded interval. One may compute $\pi$ to the requisite accuracy
by the arctangent series at $1/5$ and $1/239$ in Machin's formula.
The Lean proof uses the alternative
$\pi/4=\arctan(1/2)+\arctan(1/3)$, for which the series also
converge geometrically.
Use exact operations on the dyadics, including the linear convolutions
by integer packing, and postpone the division by $N$ until the end.
The bit lengths stay polylogarithmic. Each linear layer adds at most
$O(B+\log(2n))$ bits, there are $O(\log(2n))$ layers, and only the
pointwise product multiplies two data-dependent quantities.

In the maximum norm, each exact or approximate linear layer has operator
norm at most $4N$ and the difference has norm at most $2N\,2^{-B}$.
This follows directly from the row sums for the diagonal scalings and
the convolution by the chirp in Bluestein's identity. Telescoping the
products of layers, and expanding the difference at the pointwise product
by bilinearity, bounds the final error by
$(4N)^{O(\log(2n))}n^{O(1)}2^{-B}$. For a large enough $C$ this is less
than $1/2$. Rounding the real parts recovers the integer coefficients.
The total bit cost and storage are $\widetilde O(N)$.
\end{proof}

\section{A deterministic construction with linear space}\label{sec:elementary}

\begin{theorem}\label{thm:elementary}
A zero-sum instance can be realised deterministically in $O(n^{3/2})$
time and $O(n)$ words, using only group arithmetic, table operations
and arithmetic on polynomially bounded integers.
\end{theorem}

\begin{proof}
Use the group order of Appendix~\ref{sec:cells}. We work in blocks.
When $m$ indices remain, finish with single insertions and the forced
last slot if $m\le\max\{2,\sqrt n\}$. Otherwise let
\[
             k=\min\{m,\lfloor n/\lfloor\sqrt m\rfloor\rfloor\}.
\]
Here $k\ge2$ and $k^3\le k^2m\le 4n^2$. Partition the group into at most
$\lfloor m/k\rfloor$ cells as above. Pick $k$ holes $P$ in one cell and
$k$ remaining indices $C$ whose labels are in one cell. The sums of all
triples from these lists lie in a known cell of size $O(nk/m)$.

Maintain the counts of unordered pairs of distinct holes of $P$ by
their sum. Form the initial table by direct enumeration in $O(n+k^2)$
time. Begin a batch whenever $|P|\ge2$ and $|P|\ge k/2$. For each
insertion in the batch, remove two holes from $P$ and one index from $C$.
The new hole is ignored until the next block. Thus $|C|\ge k/2$
throughout, and a block realises some $d$ indices with $k/4\le d\le k/2$.

At the start of a batch there are $|C|\binom{|P|}{2}=\Omega(k^3)$
triples. We find a sum $h$ with $\Omega(k^2m/n)$ triples as follows.
Take prefix sums of the pair table in rank order. List the possible
sum cell as at most two rank intervals, concatenated and padded with
empty slots to the next power of two. Repeatedly keep the half with
more triples, breaking ties arbitrarily. Each half still consists of
at most two rank intervals after dropping padding. To count the triples in a rank
interval $I$, for each $i\in C$ sum the pair counts on $I-x_i$ using
property (iii) and prefix sums. The same property holds for $I-x_i$
as for $w-I$, by the cell translation rule. The retained fraction
is at least one half at every split, giving the desired multiplicity.
The search takes $O(n+k\log^{O(1)}(2n))=O(n)$ since $k=O(n^{2/3})$.

Scan $C$ in any order. If the count for $h-x_i$ is positive, find
a pair of that sum by scanning $P$ and looking up the partner in a
membership table. Delete both holes and update the counts by enumerating
the other holes. This costs $O(k)$ per selected pair. Apply the
insertions using Lemma~\ref{lem:disjoint}. The choice is maximal,
since removing holes cannot make a pair available to a skipped index.
Any index and any hole occur in at most $k$ triples of sum $h$.
Each accepted triple thus rules out at most $3k$ triples, including
itself, so the batch realises $\Omega(km/n)$ indices.

There are $O(n/m)$ batches per block, at $O(n)$ time each plus
$O(k^2)$ for all pair searches and updates in the block. The candidate
lists can be rebuilt in $O(n)$ time. The block cost is $O(n^2/m)$.
To sum these costs, put
\[
                  \Psi(m)=n\sqrt m-n^2/m .
\]
When $k=m$, the reciprocal term alone gives
$\Psi(m)-\Psi(m-d)\ge n^2d/m^2\ge n^2/(4m)$. Otherwise
$k\ge n/(2\sqrt m)$, and the square-root term gives
\[
     \Psi(m)-\Psi(m-d)\ge \frac{nd}{2\sqrt m}\ge \frac{n^2}{16m}.
\]
All block endpoints lie between $\sqrt n/2$ and $n$, on which
$-2n^{3/2}\le\Psi\le n^{3/2}$. The bound follows by telescoping
and adding $O(n^{3/2})$ for the last single insertions. The tables
require $O(n)$ words.
\end{proof}

For the cyclic group there is a further simplification. Choose
minimum-span windows of $k$ holes and $k$ labels in the sorted ordinary
representatives. The partition into $\lfloor m/k\rfloor$ equal or nearly
equal intervals gives the same span bound. Use ordinary integer sums
for the pair table and for the search, reducing modulo $n$ only for
the path operation. This is the version implemented in
\texttt{modulargame.cpp} in the accompanying repository
(Section~\ref{sec:lean}).

\section{The best next reflection from a prescribed state}
\label{sec:shortest-path}

Suppose there are $m\ge2$ holes $H$ and $d$ distinct remaining
values $X$. Put
\[
  L_*=\min_{x\in X,\ s\ne t\in H}\ell_{x+s+t}(s),
  \qquad
  B(n,m,d)=\min\left\{n,\frac{n^2}{m^2},
                              \frac{n^{3/2}}{m\sqrt d}\right\}.
\]
We bound one insertion from this state, allowing both orientations.
An algorithm starting from scratch may never encounter such a state.

\begin{theorem}\label{thm:shortest-path}
Choose a uniform distinct value $x\in X$ and, independently, a
uniform ordered pair of distinct holes. The shorter path length $Z$
satisfies
\[
      L_*\le\mathbb E Z\le
      (n-m)\min\left\{\frac12,\frac{n}{m(m-1)},
                            \frac1m\sqrt{\frac nd}\right\}.
\]
The bound $O(B(n,m,d))$ is sharp up to absolute factors in the
sizes. For every $1\le d\le M\le N$ with $M\ge2$, there is a
cyclic example with $n=\Theta(N)$, $m=\Theta(M)$, exactly $d$
distinct remaining values, and $L_*=\Omega(B(n,m,d))$.
In particular, examples with $m=\Theta(\sqrt n)$ and $d=1$, or
$m=d=\Theta(n^{1/3})$, can force $L_*\ge n/2-o(n)$.
\end{theorem}

\begin{proof}
The first bound in the minimum follows from disjointness. For
fixed $x$, summing over $h$ gives the second, since $h,s$ determine
$t$. For the third, $Z^2\le\ell_h(s)\ell_h(t)$ and $h,s,t$
determine $x$. By Cauchy--Schwarz the diagonal contributes at
least a $1/m$ fraction of each squared sum below. Thus
\[
   dm(m-1)\mathbb E[Z^2]\le
   \sum_h\sum_{s\ne t\in H}\ell_h(s)\ell_h(t)\le
   \frac{m-1}{m}\sum_h\left(\sum_{s\in H}\ell_h(s)\right)^2
   \le \frac{m-1}{m}n(n-m)^2.
\]
Now use $(\mathbb E Z)^2\le\mathbb E[Z^2]$. Inspecting the paths
alternately until the first failed lookup takes $2Z+1$ probes
if the first orientation wins, including ties, and $2Z+2$ otherwise.
One can then perform the shorter insertion in $O(1+Z)$ time.

\paragraph{Sizes for the construction.}
Take a positive multiple $a$ of $28$ and let $b,t$ each be
$1$ or a prime greater than $7$. Put $m=ab$, $k=bt$ and require
$d\le\min(m,k)$. We will construct a cyclic example with
\[
              n=140Pk,\qquad P=\Theta(a^2),\qquad
              L_*\ge n/(2b)-O(at)=\Omega(a^2t).
\]
Choose a prime $a<p<2a$ by Bertrand's postulate. Take $P\ge4p^2$
coprime to $140k$ and put
\[
    c_+=\lfloor(5P-3a)/2\rfloor,\quad
    c_-=\lceil(5P-3a)/2\rceil,\quad l_\pm=c_\pm+2 .
\]
Require $t$ coprime to both $l_\pm$. Among the first five integers
congruent to $1$ modulo $140$ above $4p^2$ at most four are
excluded, by divisibility of $P$ by the primes $b,t$ or of either
$2l_\pm=5P-3a+4\mp1$ by $t$, ignoring unit parameters.
In $\mathbb Z_P=\mathbb Z/P\mathbb Z$ use the Sidon set
\[
            U=\{2pi+(i^2\bmod p):1\le i\le a\}
\]
of Erd\H os and Tur\'an~\cite[p.~213]{ErdosTuran1941}. Sums do
not wrap or carry in base $2p$, so they specify $i+j$ and
$i^2+j^2\bmod p$, hence the unordered pair, allowing repetition.

\paragraph{Selecting a long cycle by a reflection.}
On $V=\mathbb Z_P\times\mathbb Z_5$ mark the points $(y,0)$
with $y\in U$. For $h\in\mathbb Z_P$ let $R_h(y,j)=(h-y,-j)$.
We construct fixed permutations $\tau_i$ with $\tau_{27}$ the
identity so that
\[
           T_h=\tau_{27} R_h\,\tau_{26}R_h\cdots\tau_0R_h
\]
has the following property. For $h=s+u$ with $s,u\in U$ distinct,
their marked points lie on separate cycles of lengths $l_+,l_-$
with no other marked points. For $s=u$ its point alone lies on a
cycle of length $l_+$ with no other marked points.

Partition $\mathbb Z_P$ into $W_+,W_-$ by taking zero and one
member of each nonzero pair $\{v,-v\}$ in $W_+$. For each sign
test the three conditions
\[
                  y\in U,\quad h-y\in U,\quad h-2y\in W_\pm .
\]
The first two select exactly $s,u$. The last separates them if
distinct and selects sign $+$ if equal. For sign $+$ take
$(i,j)=(1,2)$, and for sign $-$ take $(i,j)=(3,4)$. On the five
second coordinates at each $y$, let $A,B,C$ apply the transpositions
$(0\ i),(i\ j),(0\ i)$ respectively if the corresponding condition
holds, and otherwise act identically. Here $A$ is fixed. For $B$,
conjugate the fixed transposition of $-i,-j$ on $U$ by $R_h$.
For $C$, first double $y$, perform the analogous conjugate on
$W_\pm$ with $0,-i$, and undo the doubling.

The commutator $[[A,B],C]$, where $[A,B]=ABA^{-1}B^{-1}$,
is a three-cycle on $0,i,j$ exactly when all three tests pass.
Indeed, when both first tests pass their commutator is a
three-cycle inverted by the last transposition. This use of
commutators for conjunction is classical in permutation branching
programs~\cite[proof of Theorem~1, p.~153]{Barrington1989}.
Each sign uses twelve reflections. Apply both words, then a fixed
permutation fixing $(y,0),(y,2),(y,4)$ for $y\in U$ and splitting
the rest into two cycles of lengths $c_+,c_-$. Put all $(y,1)$
with $y\in U$ on the first cycle and all $(y,3)$ with $y\in U$
on the second. Each active three-cycle inserts two fixed points
into its long cycle, proving the desired property. Add two
cancelling reflections at each end and combine consecutive fixed
permutations to obtain the displayed form of $T_h$.

\paragraph{One permutation for all choices.}
Use the cyclic group $G=V\times\mathbb Z_{28}\times\mathbb Z_k$.
With layer indices modulo $28$, define
\[
    \sigma^{-1}(v,j,z)=(\tau_{-j}(v),1-j,z+e_{-j}),
    \qquad e_{26}=-1,\quad e_i=0\ (i\ne26).
\]
This is a permutation. Take holes
$H=\{((y,0),0,z):y\in U,\ z\in t\mathbb Z_k\}$ and assign
$(p,\sigma(p))$ elsewhere. The unused destinations are $H$ shifted
by one layer, since $\tau_{27}$ is the identity. Their sum equals
the sum of $H$ because $28\mid m$. Thus the old differences sum
to zero. Take the remaining $m$ differences on the last coordinate
with total zero and $d$ distinct values. For odd $d$ use zero and
$(d-1)/2$ distinct nonzero opposite pairs and pad with zeros.
For even $d$ use $d/2$ such pairs and pad by repeating a pair.
Here $k$ is odd and $m$ even.

The reflection parameter has the form $H'=((h,0),0,x)$ with
$h=s+u$ as above. In the full graph for $\sigma$, walking backwards
applies $F(p)=\sigma^{-1}(H'-p)$, so
\[
 F(v,j,z)=(\tau_j R_h(v),j+1,x-z+e_j),\qquad
 F^{28}(v,0,z)=(T_h(v),0,z+1).
\]
Starting from either chosen hole, a return to a hole requires
layer zero. In units of $28$ steps the marked point returns
exactly at multiples of $l_+$ or $l_-$ according to its sign,
and the last coordinate returns to $t\mathbb Z_k$ exactly at
multiples of $t$. Thus the first return is after $28t l_\pm$
steps. The partial graph omits the backwards step entering a
hole. This gives length $28t l_\pm-1$ and the claimed lower bound.

\paragraph{Covering the size ranges.}
Put $b_0=\max\{1,M^2/N,M\sqrt{d/N}\}$,
$a_0=M/b_0$ and $t_0=Nb_0/M^2$. All three are at least one.
Round each up to an admissible value within a constant factor,
using Bertrand's postulate. Then $m\ge M$, $k\ge b_0t_0\ge d$,
$n=\Theta(a_0^2b_0t_0)=\Theta(N)$ and
$a^2t=\Theta(N/b_0)=\Theta(B(n,m,d))$.
For the two final examples in the statement use $b=1$ and
respectively $t=d=1$ or $a<t<2a$ with $d=a$.
\end{proof}

\begin{corollary}\label{cor:short}
If the maximum multiplicity is $f$, a zero-sum instance can be solved in
expected $O(n^{4/3}f^{1/3})$ time and linear space by choosing a
uniform pending index and a uniform ordered pair of distinct holes,
then inserting in the cheaper orientation.
\end{corollary}

\begin{proof}
For fixed $h,s,t$ there are at most $f$ eligible indices. The same
second-moment estimate as in Theorem~\ref{thm:shortest-path} gives
\[
  \mathbb E[Z^2\mid\text{current state}]\le
             \frac{fn(n-m)^2}{m^3} .
\]
Thus the expected work of the parallel search and insertion is
$O(1+\min\{n,\sqrt f(n/m)^{3/2}\})$. Sum the first bound up to
$m=\lceil(nf)^{1/3}\rceil$ and the second for larger $m$.
Both index sets can be sampled and updated with arrays.
\end{proof}

\subsection{Cost from the empty state with a choice of orientation}
\label{sec:short-example}

\begin{proposition}\label{prop:short-example}
In $\mathbb Z_n$ take $a=\lfloor(n-1)/2\rfloor$ ones, $n-1-a$
zeros and one copy of $-a$. The algorithm of
Corollary~\ref{cor:short} traverses $\Theta(n\log n)$ old arcs
in expectation, even counting only the paths it actually reverses.
Use the first orientation on ties. The result holds for every
fixed order of the labels and hence for a uniform random shuffle.
\end{proposition}

\begin{proof}
First replace the balancing label $-a$ by zero. The first $n-1$
insertions still work. In this binary process partition the circle
into gaps from each unused destination, included, to the next,
excluded. Each gap consists of $u$ unit sources, a hole, and $v$
zero sources, in this order. Indeed the first source cannot be
a zero, the last cannot be a unit, and every interior destination
must be covered exactly once. Write $w=u+v+1$ for the gap length.

For next label zero and holes $s,t$ the backward walk from $s$
in $D_{s+t}$ visits alternately unit sources $t-1,t-2,\ldots$
and zero sources $s+1,s+2,\ldots$. Its length is therefore
$\min\{2u_t,2v_s+1\}$, with subscripts denoting gaps. For label
one it is $\min\{2v_t,2u_s+1\}$ by symmetry. For zero each
traversed unit moves the hole at $t$ one step left, changing a
unit to zero. Each traversed zero moves the hole at $s$ one step
right, changing a zero to a unit. The final placement makes gap
$t$ entirely zero if $u_t\le v_s$, merging it into its predecessor.
Otherwise gap $s$ becomes entirely unit and merges into its
successor. For label one exchange the two types and directions.

Initially give the gaps temporary names in uniform cyclic order.
Draw two distinct surviving names uniformly, learning the required
neighbor only when a gap disappears. Both path lengths, the chosen
orientation, the disappearing gap and the side to merge into are
determined by the two records. Keep the neighbor's name. Conditional
on all selections and revelations the surviving order stays uniform,
since the deleted name can be reinserted uniquely on the specified
side of the revealed neighbor. At $m$ holes the disappearing length
$w$ has mean at most $2n/m$, and its neighbor has conditional mean
$(n-w)/(m-1)$. Thus $P_m=\sum_i w_i^2$ satisfies
\[
  \mathbb E(P_{m-1}-P_m)\le\frac{4n^2}{m(m-1)},
  \qquad \mathbb E P_m\le4n^2/m.
\]

For the selected length $\ell_m$ put $B_m=256n/m$ and
\[
 T_m=\min\{\ell_m,2B_m\},\qquad V_m=\sum_i\min\{u_i,v_i,B_m\}.
\]
Before the merge the potential decreases by at most $T_m$,
since each traversal changes it by at most one and just two
gaps are involved. The disappearing gap is pure, so the merge
contributes a nonnegative gain $G_m$ in its neighbor at the old
cap. Since the cap grows,
\[
                 2T_m+V_{m-1}-V_m\ge T_m+G_m .
\]

For $n^{0.99}\le m\le n/8$, with probability at least $1/2$
we have $P_m\le8n^2/m$. Among gaps of length at most $B_m$
each type then occupies at least $n/4$ sites for large $n$,
since the other gaps have total length at most $n/32$.
Put $z=n/(32m)$. Among the retained gaps either $\Omega(m)$
have both counts at least $z$, or $\Omega(m)$ have $u-v\ge z$
and $\Omega(m)$ have $v-u\ge z$. Indeed $u<2z$ outside the
first two classes, and similarly for $v$.
In the first case, with constant probability both selected gaps
have both counts at least $z$, forcing $T_m\ge z$.
In the second, with constant probability both have $u-v\ge z$.
The disappearing length is at least $z$. Its uniform neighbor
has the opposite excess to its final type by at least $z$ and
lies outside the selected pair with constant probability.
This gives $G_m\ge z$ since the old potential there is at most
$B_m/2$. Taking expectations and telescoping $V_m\le n/2$ proves
$\mathbb E\sum_{m\ge n^{0.99}}T_m=\Omega(n\log n)$.

Now couple to the real process with $-a$ in its prescribed
position. Call a binary gap clean if all its sources agree in
the two runs, on vacancy and value, and both its boundary
destinations are free in the real run. Sample through a bijection
of the hole sets fixing the hole of every clean gap. Unless
inserting $-a$ or sampling an unclean gap, both paths agree
because every queried destination is interior to a selected gap
or on its boundary. The changes agree and the number of unclean
gaps cannot increase, as the binary partition only coarsens.

An exceptional step adds at most $15$ unclean gaps. Indeed the
old sources $p_i$ in backward order on the selected real path,
with displacements $x_i$, satisfy $p_{i+2}=p_i+x_{i+1}-x_{i+2}$.
There is at most one nonbinary $x_i$. In each of the at most
two binary runs, even and odd positions separately cover intervals
of old occupied sites. Each interval meets at most two clean
gaps since each contains a real hole. This gives eight gaps.
Allow one for the exceptional source, two for the chosen real
holes, two for the binary update and two adjacent to the one
free destination consumed in the real run.

Let $J$ count exceptional steps other than the insertion of $-a$,
plus one. At most $15J$ gaps are unclean, so at $m$ holes the
conditional probability of increasing $J$ is at most $30J/m$.
Down to $n^{0.99}$ holes the final mean of $J$ is therefore
at most $\prod_{m=\lceil n^{0.99}\rceil}^n(1+30/m)=O(n^{0.30})$.
The expected capped cost lost to exceptions is $O(n^{0.31})$,
proving the lower bound. For the upper bound temporarily delete
the balancing edge when present. The binary path formula gives
mean at most $2n/m$ per orientation. A real path can differ only
if the removed destination bounds one of the selected gaps,
of probability at most $4/m$. Charge at most $n$ in that event
and once for insertion of $-a$. Summation proves the upper bound.
\end{proof}

\subsection{The same lower bound at exact sizes}
\label{sec:exact-path}

For the asymptotic scale $B$ one can also prescribe the exact cyclic
order, hole count and support size simultaneously, provided the hole
density is sufficiently small. The price is a smaller absolute
constant in the path length. This variant works for prime orders.

\begin{theorem}\label{thm:exact-path}
There exist absolute constants $c,c'>0$ such that for every triple
of integers $2\le m\le cn$ and $1\le d\le m$ there is a compatible
partial state in $\mathbb Z_n$ with exactly $m$ holes and $d$ distinct
remaining values in which
\[
                          L_*\ge c' B(n,m,d).
\]
Consequently the worst cost $1+L_*$ in $\mathbb Z_n$ is
$\Theta(B(n,m,d))$ for every exact triple $2\le m\le n$, $1\le d\le m$
for which a compatible cyclic state exists.
\end{theorem}

\begin{proof}
We first choose parameters. Put $N=cn$, for a sufficiently small
absolute $c$ to be fixed below. Use
\[
   b_0=\max\{1,m^2/N,m\sqrt{d/N}\},\qquad
   a_0=m/b_0,\qquad t_0=Nb_0/m^2 .
\]
They are all at least one, since $m\le N$. Put $b=\lceil b_0\rceil$,
$a=\max\{2,\lceil m/b\rceil\}$ and take $t=1$ if $t_0=1$, otherwise
a prime between $8t_0$ and $16t_0$ by Bertrand's postulate. Then
\[
        ab\ge m,\qquad k=bt\ge d,\qquad
        a^2 k=\Theta(N),\qquad a^2t=\Theta(B(N,m,d)).
\]
Use the preceding construction of $p,P,U,c_\pm,l_\pm,T_h$ for
this $a$, requiring only that $P$ is odd and $t$ is coprime to
$l_\pm$. For either parity of $a$ the two values $2l_\pm$ are
affine in $P$ of slope five when $P$ varies over odd integers.
At most two of the first three odd choices above $4p^2$ are
excluded. Thus $P=\Theta(a^2)$. No coprimality with $n$ is needed.

\paragraph{Paired reflections.}
Write $Y=\{0,\ldots,P-1\}\times\mathbb Z_5\times\{0,\ldots,k-1\}$.
The word for $T_h$ groups into fourteen successive pairs of
reflections, indexed by $i=0,\ldots,13$. Each pair acts on $Y$ by
\begin{equation}\label{eq:digit-pair}
                 (y,j,z)\longmapsto
                  A_i(y,-B_{i,h-y}(-j),z)
\end{equation}
where $B_{i,u}$ permutes the five tags and depends only on
$u\bmod P$, and $A_i$ is a fixed permutation of $Y$. Indeed the
only operations between the two reflections of each pair are
conditional tag transpositions or the identity. All fixed operations
between pairs go into $A_i$. In order of application, pair zero
cancels, pairs $1$--$6$ implement the positive sign, pairs
$7$--$12$ the negative sign and pair $13$ cancels. In particular
the doubling before an occurrence of $C$ and the inverse doubling
after it belong to the fixed operations on either side of its
reflection pair. Include the fixed long-cycle permutation in
$A_{12}$ and also advance $z$ there by one modulo $k$.
The final cancelling pair has $B_{13,u}$ and $A_{13}$
both the identity. Thus the product sends $(y,j,z)$ to
$(T_h(y,j),z+1\bmod k)$.

\paragraph{Intervals in a single cyclic group.}
Set $R=4P$ and $D=64Pk$. We can take $c=2^{-27}$ so that
$n\ge512D$. Indeed $P\le18a^2$, $a\le2a_0$, $b\le2b_0$
and $t\le16t_0$. Select any $m$ points
$\mathcal H\subseteq U\times\{0,t,\ldots,(b-1)t\}$.
Our holes will be $y+Rz$ for $(y,z)\in\mathcal H$.
Use remaining labels $Rx$ with $|x|\le k$ having exactly $d$
distinct values and $\sum x=\eta$ equal to zero or one.
For odd $d$ use zero and $(d-1)/2$ opposite pairs and pad with
zeros. For even $d$ use the pairs $\pm1,\ldots,\pm d/2$, repeat
the first pair as needed and add one extra $+1$ if $m$ is odd.
In the odd $d$ case use the analogous consecutive pairs.

Give the members of $\mathcal H$ types
$\epsilon\in\{-3,-1,1,2\}$ of sum zero. For even $m$ use pairs
$-1,1$. For odd $m$ use one triple $-3,1,2$ and pairs thereafter.
Let $\eta_{-3}=\eta$ and all other $\eta_\epsilon=0$. Thus the
sum of the $\eta_\epsilon$ over $\mathcal H$ is $\eta$, since
$\eta=1$ requires odd $m$.

For $i<13$ use the single type $\epsilon=0$, with $\eta_0=0$.
For $i=13$ use the four types, assigning $(y,j,z)$ the type of
$(y,z)$ on the marked holes with $j=0$ and type $1$ elsewhere.
Call the resulting function $\epsilon_i(y,j,z)$. Assign distinct
integer coefficients $C_{i,j,\epsilon},J_{i,j,\epsilon}$ of
absolute value at most $180$ over all these indices, imposing
\[
              C_{0,0,0}=0,\qquad J_{13,0,\epsilon}=-\epsilon .
\]
There are only $170$ coefficients. Encode the even layers as
\[
   E_i(y,j,z)=D C_{i,j,\epsilon}+y+Rz,\qquad
                        \epsilon=\epsilon_i(y,j,z).
\]
We now specify part of a permutation $\sigma^{-1}$ of
$\mathbb Z_n$. For $-P\le u\le P$, $-2k\le w\le3k$, every $i,j$
and each of its allowed types put
\[
 \sigma^{-1}(-D C_{i,j,\epsilon}+u+Rw)
      =D J_{i,\nu,\epsilon}+u+R(w-\eta_\epsilon),
       \qquad \nu=B_{i,u}(-j).
\]
The right side is the odd layer. For each $(y,j,z)\in Y$ prescribe
also, with $\epsilon=\epsilon_i(y,j,z)$,
\[
 \sigma^{-1}(-D J_{i,-j,\epsilon}+y+R(z+\eta_\epsilon))
                       = E_{i+1}(A_i(y,j,z)),
\]
using subscripts $i+1$ modulo $14$ on $E$.

These prescriptions form a partial bijection. On either side of
the two displays the intervals centered at multiples of $D$ are
disjoint for different coefficients, since the offsets have
magnitude below $D/2$ and $n\ge512D$. The signed digits are unique
since $R>2P$. In the first display the output tag determines $j$
once $u$ is known. In the second the $A_i$ are permutations.
Thus one may complete $\sigma^{-1}$ arbitrarily.

\paragraph{The reflected walk.}
Take $(v,\sigma(v))$ off the specified holes. The second prescription
at $i=13$ gives, for a hole $y+Rz$ of type $\epsilon$,
\[
             \sigma(y+Rz)=D\epsilon+y+R(z+\eta_\epsilon).
\]
The total of the unused destinations minus that of the holes is
$R\eta$, precisely the sum of the remaining differences. Hence
the instance is compatible.

Any selected parameter is $h+Rq$ where $h$ is the sum of the
two selected $y$ coordinates, $0\le h<P$, and $-k\le q\le 3k$.
Starting from $E_i(y,j,z)$, the first backward step in the full
permutation uses $u=h-y$ and $w=q-z$ in the first prescription.
The next uses the second prescription with tag $-\nu$.
The type agrees because it is constant for $i<13$ and
$-\nu=j$ when $i=13$. Thus the two steps implement
\eqref{eq:digit-pair} exactly. Only layer $E_0$ can contain a
hole. As before a first return requires at least $28t l_\pm$
steps in the full permutation, giving at least $28t l_\pm-1$
old arcs up to the corresponding missing edge. Taking only a
subset $\mathcal H$ can delay this return.
Therefore $L_*=\Omega(a^2t)=\Omega(B(n,m,d))$, since
$B(cn,m,d)\ge c^2 B(n,m,d)$ for $0<c\le1$.

Finally if $m>cn$ then $1\le B(n,m,d)\le c^{-2}$, so counting
the insertion itself gives the lower bound on $1+L_*$ whenever
a compatible state exists. Existence for $m<n$ follows by taking
any $m$ labels with the specified support size, extending them to
a zero-sum list by one correction and zeros, constructing a full
witness by the insertion rule, and deleting the chosen $m$ entries.
When $m=n$ existence means that a zero-sum list of that support
size exists. The upper bound follows from
Theorem~\ref{thm:shortest-path}.
\end{proof}

\begingroup
\small\raggedright

\endgroup
\end{document}